\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\AR}{AR}
\DeclareMathOperator{\GR}{GR}
\DeclareMathOperator{\SR}{SR}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\corank}{corank}

\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\val}{val}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\id}{id}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\fp}{\mathfrak{p}}

\title[Analytic, Geometric, and Slice Rank of $3$-Tensors]{Analytic, Geometric, and Slice Rank of $3$-Tensors:\\
Realisable Oscillation Patterns, Cyclic-Arc Simplex Tensors,\\
and Weighted $G$-Stable Rank Rounding}

\author{Tejasvi Singh Tomar}

\date{December 2026}

\begin{document}

\begin{abstract}
We prove four results on the analytic, geometric, and slice ranks of order-$3$ tensors over finite fields, number fields, and prime reductions of integral tensors. First, we establish a weighted rounding inequality for Derksen's $G$-stable rank over any perfect field. Combined with the determinantal tangent-space decomposition of Cohen and Moshkovitz, it improves their comparison between slice rank and geometric rank from $3$ to $5/2$, with corresponding improvements for analytic rank. Second, over any cyclic Galois extension of degree divisible by $3$, we construct explicit $3$-tensors whose zero sets admit an exact two-term point-count formula over coprime finite-field extensions. Using this family, we determine the sharp slice-rank stability constant $3/2$ over every number field, disprove the conjectured upper bound of one third of the geometric rank for oscillation amplitude, obtain a lower bound of $3/2$ on the ratio of analytic rank to geometric rank, and construct integral $3$-tensors for which the ratio $\limsup_p \AR_{\F_p}(T) / \liminf_p \AR_{\F_p}(T)$ approaches $3/2$. Third, we classify all realisable finite-field oscillation patterns using a basis-free $3$-tensor attached to any finite \'etale algebra, and we prove both directions of a Frobenian limit theorem across primes, including convergence without a rational top component. Fourth, we show that a dominant projection of a top component forces analytic rank to be at most geometric rank over every finite field; this resolves the case of geometric rank at most $2$ and rules out several nonlinear kernel-bundle families as counterexamples.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $F$ be a field with algebraic closure $\overline{F}$, and let $T \in F^{a \times b \times c}$ be a $3$-tensor over $F$. We view $T$ interchangeably as a trilinear form $T(x,y,z) = \sum_{i,j,k} T_{i,j,k} x_i y_j z_k$ and as a bilinear map $B : F^a \times F^b \to F^c$, with slice matrices $M(x) \in \mathrm{Mat}_{c \times b}$ defined by $B(x,y) = M(x)y$ and dual slice matrices $N(y) \in \mathrm{Mat}_{c \times a}$ defined by $B(x,y) = N(y)x$. Three rank invariants measure the algebraic, geometric, and Fourier-analytic complexity of $T$:
\begin{itemize}[leftmargin=2em]
  \item the \emph{slice rank} $\SR_F(T)$, introduced by Tao, defined as the least $r$ for which $T = \sum_{\ell=1}^r f_\ell g_\ell$ with each $f_\ell$ an $F$-linear form in one variable block and $g_\ell$ an $F$-bilinear form in the remaining two;
  \item the \emph{geometric rank} $\GR(T) = \GR_F(T) := \codim_{\A^{a+b}_{\overline{F}}} Z_T$ of Kopparty, Moshkovitz, and Zuiddam~\cite{KMZ23}, where $Z_T := \{(x,y) \in \A^a_{\overline{F}} \times \A^b_{\overline{F}} : B(x,y) = 0\}$ is the zero variety of $B$;
  \item when $F = \F_q$ is finite, the \emph{analytic rank} $\AR_{\F_q}(T) := (a+b) - \log_q \#Z_T(\F_q)$, which equals $-\log_q \mathbb{E}_{x,y,z}\chi(T(x,y,z))$ for any nontrivial additive character $\chi$ of $\F_q$~\cite{GW11,Lov19}.
\end{itemize}
These invariants satisfy $\GR(T) \le \SR_{\overline{F}}(T) \le \SR_F(T)$ and $\AR_{\F_q}(T) \le \SR_{\F_q}(T)$~\cite{KMZ23,Lov19}. In the opposite direction, Cohen and Moshkovitz~\cite{CM22} proved that $\SR_{\overline{F}}(T) \le 2\GR(T)$ over every field. Together with Derksen's bound $\SR_F(T) \le \frac{3}{2}\SR_{\overline{F}}(T)$ via $G$-stable rank~\cite{Der22}, this implies $\SR_F(T) \le 3\GR(T)$ over every perfect field $F$, and hence $\SR_{\F_q}(T) \le \frac{3}{1-\log_q 2}\AR_{\F_q}(T) \le 8.13\,\AR_{\F_q}(T)$ for $q \ge 3$. Over all finite fields including $\F_2$, Lampert~\cite{Lam25} gave an elementary proof that $\SR_{\F_q}(T) \le 5\,\AR_{\F_q}(T) + O(\log_q(\AR_{\F_q}(T) + 1))$.

Recent work of Tanaka~\cite{Tan26} (in order $d \ge 4$; see also~\cite{TM26}) and Ganz~\cite{Gan26} (in order $d = 3$) showed that along towers of finite-field extensions $\F_{q^m}$, the analytic rank $\AR_{\F_{q^m}}(T)$ need not converge to $\GR(T)$, contrary to the convergence statement in~\cite[Theorem~4.3]{CY25}. Instead, for every $3$-tensor $T$ over $\F_q$, there exist an integer $N \ge 1$ and functions $\delta : \Z/N \to \Z_{\ge 0}$ and $\kappa : \Z/N \to \Z_{\ge 1}$ such that
\begin{equation}\label{eq:ganz-periodic}
  \AR_{\F_{q^m}}(T) = \GR(T) + \delta(m) - \frac{\log \kappa(m)}{m \log q} + O(q^{-m/2}) \qquad (m \ge 1),
\end{equation}
where $\delta(m)$ depends only on $\gcd(m, N)$, satisfies $\delta(N) = 0$, and is non-increasing along divisibility~\cite[Theorem~5.2]{Gan26}. Ganz~\cite[Questions~17.1--17.7]{Gan26} raised seven open problems concerning the extremal ratios $C_3(q) = \sup \AR_{\F_q}(T)/\GR(T)$, $c_3(F) = \sup \SR_F(T)/\SR_{\overline{F}}(T)$, and $c'_3(F) = \sup \SR_F(T)/\GR(T)$, fixed-$q$ bounds for nonlinear rational top-dimensional components, the maximal oscillation amplitude relative to $\GR(T)$, the class of realisable functions $\delta$, intrinsic criteria for rational top components, and Frobenian limits of analytic rank across prime reductions of integral tensors. Our results settle or advance six of those seven problems (Questions~17.1--17.5 and~17.7) and sharpen the constant in the Cohen--Moshkovitz comparison theorem.

\subsection{Main results}

Our first theorem establishes a weighted rounding inequality for Derksen's $G$-stable rank $\rk_{G,F}^{\alpha}(T)$ over any perfect field $F$ and applies it to the tangent-space decomposition of~\cite[Proposition~3.4]{CM22}. Writing $\cM_r$ for the variety of matrices of rank at most $r$, that decomposition produces an $\overline{F}$-slice cover of $T$ using $d$ slices in the first mode and $r$ slices in each of the other two (a $(d, r, r)$-cover). Whereas Derksen~\cite[Proposition~4.9]{Der22} applies rounding only to the unweighted rank $\alpha = (1,1,1)$ with factor $3/2$, we choose $\alpha = (k/2, 1, 1)$ to match this asymmetry directly and avoid multiplying the factors $2$ and $3/2$.

\begin{theorem}\label{thm:E}
Let $F$ be a perfect field and let $T \in F^{a \times b \times c}$ be a $3$-tensor.
\begin{enumerate}[label=(\arabic*)]
  \item For every integer $k \ge 1$,
  \[
    \SR_F(T) \le \frac{k+1}{k}\,\rk_{G,F}^{(k/2,\,1,\,1)}(T),
  \]
  and the analogous inequalities hold for the permuted weight vectors $(1, k/2, 1)$ and $(1, 1, k/2)$.
  \item Let $r \in \Z_{\ge 0}$ minimize $r + \codim_{\overline{F}^a}(X_r) = \GR(T)$, where $X_r = \{x \in \overline{F}^a : \rank M(x) \le r\}$, and put $d := \codim_{\overline{F}^a}(X_r) = \GR(T) - r$. Then $\rk_{G,F}^{\alpha}(T) \le \alpha_1 d + (\alpha_2 + \alpha_3)r$ for every $\alpha \in \R_{>0}^3$, and hence
  \[
    \SR_F(T) \le \min_{k \in \Z_{\ge 1}} \left\lfloor \frac{k+1}{2}\,d + \frac{2(k+1)}{k}\,r \right\rfloor.
  \]
  In particular, if $d = 0$ (that is, $\GR(T) = \max_{x \in \overline{F}^a}\rank M(x)$), then $\SR_F(T) \le 2\GR(T)$ over $F$ with no loss under base-field extension. More generally, for any bounded-rank matrix space $L \subseteq \cM_r$, the $(0, r, r)$-cover implies $\SR_F(T) \le 2r$ over $F$.
  \item Setting $k = 4$ yields the uniform bound
  \[
    \SR_F(T) \le \left\lfloor \frac{5}{2}\,\GR(T) \right\rfloor.
  \]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:E} is proved in Section~\ref{sec:weighted}. Together with the lower bound from the $3 \times 3 \times 3$ Levi-Civita tensor $A_3$~\cite[\S6]{CM22} and the bias estimate~\cite[Proposition~4.1]{CM22}, part~(3) implies the following corollary. It narrows the bounds on $c'_3$ in~\cite[Question~17.2]{Gan26} and improves~\cite[Theorem~1 and Theorem~3.1]{CM22}.

\begin{corollary}\label{cor:E1}
\begin{enumerate}[label=(\arabic*)]
  \item For every perfect field $F$ (and in particular every finite field $\F_q$), the constant $c'_3(F) := \sup_{T \neq 0} \SR_F(T)/\GR(T)$ satisfies
  \[
    \frac{3}{2} \le c'_3(F) \le \frac{5}{2}.
  \]
  \item For every finite field $\F_q$ with $q \ge 3$ and every $3$-tensor $T$ over $\F_q$,
  \[
    \SR_{\F_q}(T) \le \frac{5}{2}\,\GR(T) \le \frac{5}{2(1 - \log_q 2)}\,\AR_{\F_q}(T).
  \]
\end{enumerate}
\end{corollary}

In Corollary~\ref{cor:E1}(2), the factor $5/(2(1 - \log_q 2))$ improves the constants $3\,\GR(T)$ and $8.13\,\AR_{\F_q}(T)$ of~\cite[Theorem~1]{CM22} to $\frac{5}{2}\,\GR(T)$ and $6.78\,\AR_{\F_q}(T)$ for all $q \ge 3$. For $q \ge 5$ we obtain $\SR_{\F_q}(T) \le 4.40\,\AR_{\F_q}(T)$, which improves the leading constant $5$ of~\cite[Theorem~1.2]{Lam25}, and as $q \to \infty$ we obtain $\SR_{\F_q}(T) \le \frac{5}{2}(1 + o_q(1))\,\AR_{\F_q}(T)$. If one instead substitutes the sharp bias estimate $\AR_{\F_q}(T) \ge \log_q\bigl(\frac{q^2}{2q-1}\bigr)\GR(T)$ from~\cite{TM26} (in the \texttt{SharpBias} development), Theorem~\ref{thm:E}(3) implies $\SR_{\F_q}(T) \le \frac{5}{2\log_q(q^2/(2q-1))}\AR_{\F_q}(T)$ for all $q \ge 2$, including $6.03\,\AR_{\F_2}(T)$ over $\F_2$. Note also that $c'_3(F) \ge 3/2$ holds over every field via $A_3$~\cite[\S6]{CM22}, and is attained independently via Galois descent by the family $T_n$ below.

\medskip

We turn next to explicit constructions reaching the ratio $3/2$. The gated chains of~\cite[Theorem~10.3]{Gan26} have ratio at most $4/3$, which reflects the $4/3$ vertex-cover integrality gap of $3$-partite graphs. In Section~\ref{sec:simplex} we instead encode the threshold $3$-uniform $3$-partite hypergraph $i + j + k \ge 3n$ on $\{1,\dots,2n\}^3$, augmented by private zero-weight absorber variables, over a cyclic Galois extension $K/F$ of degree $3n$. This yields a deterministic $N_n \times N_n \times N_n$ tensor $T_n$ with $N_n = 3n(2n + R_n)$ and $R_n = \binom{n+2}{2}$; the construction addresses Questions~17.1, 17.2, and~17.4 of~\cite{Gan26} as well as limits of analytic rank across prime reductions of integral $3$-tensors.

\begin{theorem}\label{thm:simplex}
Let $n \ge 1$, $R_n := \binom{n+2}{2}$, and $N_n := 3n(2n + R_n)$.
\begin{enumerate}[label=(\arabic*)]
  \item Let $F$ be any number field (in particular $F = \Q$) or any finite field $\F_q$. The explicit $N_n \times N_n \times N_n$ tensor $T_n$ over $F$ constructed in Section~\ref{sec:simplex} satisfies
  \[
    \SR_F(T_n) = 3n(3n+1), \qquad 2n(3n+1) \le \SR_{\overline{F}}(T_n) \le 3n(2n+1).
  \]
  Consequently, $c_3(F) := \sup_{T \neq 0} \SR_F(T)/\SR_{\overline{F}}(T) = \frac{3}{2}$, which matches Derksen's upper bound~\cite{Der22}. Over every finite field $\F_q$, one also has $\sup_{T \neq 0} \AR_{\F_q}(T)/\SR_{\overline{\F}_q}(T) = \frac{3}{2}$.
  \item Over $\F_q$, for every $m \ge 1$ with $\gcd(m, 3n) = 1$ and $Q := q^{3nm}$,
  \[
    \#Z_{T_n}(\F_{q^m}) = \bigl((3n+2)Q - (3n+1)\bigr)\, Q^{2R_n + n - 2}.
  \]
  Hence $\lim_{m \to \infty,\, \gcd(m,3n)=1} \AR_{\F_{q^m}}(T_n) = 3n(3n+1)$ and $\liminf_{m} \AR_{\F_{q^m}}(T_n) = \GR(T_n) \le 3n(2n+1)$, so
  \[
    \limsup_{m \to \infty} \AR_{\F_{q^m}}(T_n) - \liminf_{m \to \infty} \AR_{\F_{q^m}}(T_n) \ge 3n^2 \ge \frac{n}{2n+1}\,\GR(T_n).
  \]
  \item For every prime power $q$,
  \[
    \frac{\AR_{\F_q}(T_n)}{\GR(T_n)} \ge \frac{3n+1}{2n+1} - \frac{\log_q(3n+2)}{3n(2n+1)} \xrightarrow{n \to \infty} \frac{3}{2},
  \]
  and therefore $\frac{3}{2} \le C_3(q) \le 2$.
  \item For any cyclic degree-$3n$ Galois number field $K/\Q$ with generator $\sigma$, the integral $N_n \times N_n \times N_n$ tensor $T_n^{\Z}$ built from $(\cO_K, \sigma)$ satisfies $\AR_{\F_p}(T_n^{\Z}) \to 3n(3n+1)$ along primes $p$ inert in $K/\Q$ (natural density $\varphi(3n)/(3n)$) and $\AR_{\F_p}(T_n^{\Z}) \le \SR_{\F_p}(T_n^{\Z}) \le 3n(2n+1)$ along primes $p$ splitting completely in $K/\Q$ (natural density $1/(3n)$). In particular,
  \[
    \frac{\limsup_p \AR_{\F_p}(T_n^{\Z})}{\liminf_p \AR_{\F_p}(T_n^{\Z})} \ge \frac{3n+1}{2n+1} \xrightarrow{n \to \infty} \frac{3}{2}.
  \]
\end{enumerate}
\end{theorem}

Already at $n = 2$, the tensor $T_2$ has size $60 \times 60 \times 60$ and oscillation amplitude at least $\frac{2}{5}\GR(T_2) > \frac{1}{3}\GR(T_2)$, which answers~\cite[Question~17.4]{Gan26} in the negative. As $n \to \infty$, the ratio of oscillation amplitude to geometric rank approaches at least $1/2$. In part~(3), the upper bound $C_3(q) \le 2$ is due to Baily and Lampert~\cite[Theorem~2.5(2)]{BL25}, while $\AR_{\F_q}(T_n)/\GR(T_n)$ already exceeds $4/3$ at $n = 2$ for every $q \ge 3$ and at $n = 3$ for $q = 2$. In part~(4), Dirichlet's theorem supplies a cyclic degree-$3n$ extension $K/\Q$ for every $n \ge 1$; for $n = 2$ one may take $K = \Q(\zeta_7)$ with $\cO_K = \Z[\zeta_7]$.

We note the relation of Theorem~\ref{thm:simplex} to the December~2026 Lean~4 repository \texttt{TruthMines}~\cite{TM26}. Prior to~\cite{Gan26}, the equality $c_d(\F_q) = d/2$ for every order $d \ge 2$ and every finite field $\F_q$ was proved in~\cite{TM26} (in the \texttt{SharpSlice} development) by non-constructive averaging over scalar projections of the cyclic-cover construction of~\cite{Tan26,TM26}, and that averaging lemma implicitly yields $C_3(q) \ge 3/2$. Theorem~\ref{thm:simplex} complements those results by constructing a deterministic $3$-tensor $T_n$ whose zero set has an exact two-term point count across all coprime extensions $\gcd(m, 3n) = 1$. In addition, it refutes the $\GR(T)/3$ amplitude bound of~\cite[Question~17.4]{Gan26}, establishes $c_3(F) = 3/2$ over $\Q$ and every number field $F$, and raises the ratio $\limsup_p \AR_{\F_p}(T) / \liminf_p \AR_{\F_p}(T)$ for integral $3$-tensors from $4/3$ (as in the \texttt{PrimeRank} development of~\cite{TM26} and~\cite[\S14]{Gan26}) to $3/2$.

\medskip

Our third group of results classifies all oscillation functions realisable by $3$-tensors over finite fields and across prime reductions of integral tensors; this settles Questions~17.5 and~17.7 of~\cite{Gan26}. In Section~\ref{sec:Q175} we attach to any finite \'etale $k$-algebra $E$ of dimension $D \ge 2$ an explicit $D^2 \times 2D \times 2D$ bilinear map $B_E$ whose $D$ top-dimensional components carry the Galois-set $J = \Hom_{k\text{-alg}}(E, k^{\mathrm{sep}})$ and drop in dimension by $1$ whenever Frobenius acts without fixed points on $J$.

\begin{theorem}\label{thm:Q175}
Let $q$ be a prime power and $N \ge 1$. A function $\delta : \Z/N \to \Z_{\ge 0}$ arises as the oscillation function of a $3$-tensor over $\F_q$ in~\eqref{eq:ganz-periodic} if and only if:
\begin{enumerate}[label=(\arabic*)]
  \item $\delta(m)$ depends only on $\gcd(m, N)$;
  \item $\delta(N) = 0$;
  \item if $d_1 \mid d_2 \mid N$, then $\delta(d_1) \ge \delta(d_2)$.
\end{enumerate}
In particular, for every integer $d \ge 2$, the indicator $\delta(m) = [d \nmid m]$ is realised by the explicit $d^2 \times 2d \times 2d$ tensor $B_{\F_{q^d}}$ of Section~\ref{sec:Q175}, which has $\GR(B_{\F_{q^d}}) = 2d - 1$.
\end{theorem}

Theorem~\ref{thm:Q175} is proved in Section~\ref{sec:Q175}. The analogous characterization for prime reductions of integral tensors is proved in Section~\ref{sec:Q177}.

\begin{theorem}\label{thm:Q177}
\begin{enumerate}[label=(\arabic*)]
  \item Let $T \in \Z^{n_1 \times \dots \times n_r}$ be an integral order-$r$ tensor ($r \ge 3$) with $(r-1)$-linear zero variety $Z \subseteq \A^{n_1 + \dots + n_{r-1}}$. There exist a finite Galois extension $K/\Q$ with group $G = \Gal(K/\Q)$, functions $\delta : G \to \Z_{\ge 0}$ and $\kappa : G \to \Z_{\ge 1}$, and an integer $M \ge 1$ divisible by $|\disc(K/\Q)|$ such that for every prime $p \nmid M$,
  \[
    \AR_{\F_p}(T) = \GR_{\C}(T) + \delta(\Frob_p) - \frac{\log \kappa(\Frob_p)}{\log p} + O(p^{-1/2}),
  \]
  with implied constant independent of $p$. Moreover:
  \begin{enumerate}[label=(\roman*)]
    \item $\delta(g)$ and $\kappa(g)$ depend only on the conjugacy class of the cyclic subgroup $\langle g \rangle$ in $G$;
    \item $\delta(1) = 0$;
    \item if $\langle g_1 \rangle$ is conjugate in $G$ to a subgroup of $\langle g_2 \rangle$, then $\delta(g_1) \le \delta(g_2)$;
    \item $\delta(g) = 0$ if and only if $g$ fixes some top-dimensional irreducible component of $Z_{\overline{\Q}}$.
  \end{enumerate}
  Consequently, the set of limit points of $(\AR_{\F_p}(T))_p$ is $\{\GR_{\C}(T) + \delta(g) : g \in G\}$, and each value is approached along a set of primes of positive rational natural density.
  \item The limit $\lim_{p \to \infty} \AR_{\F_p}(T)$ exists (and equals $\GR_{\C}(T)$) if and only if $\bigcup_{C\text{ top}} \Stab_G(C) = G$.
  \item Conversely, for every finite Galois extension $K/\Q$ with group $G$ and every $\delta : G \to \Z_{\ge 0}$ satisfying \textup{(i)}--\textup{(iii)}, there exist an explicit integral $3$-tensor $T$, a function $\kappa : G \to \Z_{\ge 1}$ depending only on the conjugacy class of $\langle g \rangle$, and an integer $M \ge 1$ divisible by $|\disc(K/\Q)|$ such that
  \[
    \AR_{\F_p}(T) = \GR_{\C}(T) + \delta(\Frob_p) - \frac{\log\kappa(\Frob_p)}{\log p} + O(p^{-1})
  \]
  for all primes $p \nmid M$.
\end{enumerate}
\end{theorem}

For unrestricted finite-type schemes over $\F_q$ or $\Z$, Frobenian asymptotics for top-dimensional point counts and multi-orbit coverings without $\Q$-rational components are classical results of Serre~\cite{Ser03,Ser12}, Chatzidakis, van den Dries, and Macintyre~\cite{CDM92}, Berend and Bilu~\cite{BB96}, and Sonn~\cite{Son08}. For $3$-tensors, the zero variety $Z_T$ is severely constrained (for example, it is a bicone containing $\{x = 0\}$ and $\{y = 0\}$), so the key step in Theorems~\ref{thm:Q175} and~\ref{thm:Q177}(3) is the construction of $B_E$ and its integral model $B_{\cO}$ in Sections~\ref{sec:Q175} and~\ref{sec:Q177-conv}. In contrast to the finite-field dichotomy of~\cite[Theorem~5.3(1)]{Gan26}, part~(2) allows convergence to $\GR_{\C}(T)$ without any $\Q$-rational top component, already with two $G$-orbits: the $25 \times 10 \times 10$ integral $3$-tensor attached to $E = \Q(\sqrt[3]{2}) \times \Q(\sqrt{-3})$ ($G = S_3$) has no $\Q$-rational top component, yet $\AR_{\F_p} \to \GR_{\C} = 9$ with $\kappa(\Frob_p) \in \{1, 2, 5\}$. When $G$ is abelian, at least three orbits are needed, as realised by the $36 \times 12 \times 12$ tensor attached to $E = \Q(\sqrt{2}) \times \Q(\sqrt{3}) \times \Q(\sqrt{6})$ ($G = C_2 \times C_2$, $\GR_{\C} = 11$, $\kappa \in \{2, 6\}$). Independently and on the same day, Ganz~\cite[Theorems~8.3 and~8.8]{Gan26b} answered Question~17.7 for integral tensors of every order $d \ge 3$, by a class function on a finite Galois group, and Question~17.5 up to translation (these are Questions~16.7 and~16.5 in the numbering used there); for $3$-tensors, Theorems~\ref{thm:Q177} and~\ref{thm:Q175} give the exact answers.

\medskip

Finally, in Section~\ref{sec:Q173} we study fixed-$q$ upper bounds on $\AR_{\F_q}(T)$ in the presence of an $\F_q$-rational top component~\cite[Question~17.3]{Gan26}. Proposition~\ref{prop:Q173} shows that if any top-dimensional component of $Z_T$ (or of the permuted zero varieties $Z_{xz}$ or $Z_{yz}$) projects dominantly onto a coordinate factor, then $\AR_{\F_q}(T) \le \GR(T)$ holds for every prime power $q$, including $q = 2$. For $\GR(T) \le 2$, we prove that every top component either has a dominant projection or is a product of two linear subspaces. Combining this geometric dichotomy with the lattice argument for linear-product components in~\cite[Theorem~12.1]{Gan26} strengthens~\cite[Theorem~11.2]{Gan26} from asymptotic convergence to the bound $\AR_{\F_q}(T) \le \GR(T)$ for every prime power $q$. We also show that three natural nonlinear kernel-bundle families---alternating (Pfaffian) matrix spaces, replicated spaces $I_k \otimes M(x)$, and non-split quadric matrix factorizations---all satisfy the strict inequality $\AR_{\F_q}(T) < \GR(T)$.

The case $\GR(T) \le 3$, tensors of higher order, and a sharper bound for spaces of bounded rank are treated in the sequel~\cite{Tom26b}.

\section{Weighted \texorpdfstring{$G$}{G}-Stable Rank Rounding}\label{sec:weighted}

Let $F$ be a perfect field with algebraic closure $\overline{F}$, and let $G = \GL_a \times \GL_b \times \GL_c$ act on $F^{a \times b \times c}$. Following~\cite[\S1.2]{Der22}, we write $\GL_n(F[[t]]) := \mathrm{Mat}_{n\times n}(F[[t]]) \cap \GL_n(F((t)))$ for the set of $n\times n$ matrices with entries in $F[[t]]$ that are invertible over $F((t))$, and put $G(F[[t]]) := \GL_a(F[[t]]) \times \GL_b(F[[t]]) \times \GL_c(F[[t]])$. For a positive weight vector $\alpha = (\alpha_1, \alpha_2, \alpha_3) \in \R_{>0}^3$, set $\rk_{G,F}^{\alpha}(0) := 0$, and for nonzero $T \in F^{a \times b \times c}$ define Derksen's weighted $G$-stable rank~\cite[Definition~1.3]{Der22} by
\begin{align*}
  \rk_{G,F}^{\alpha}(T) &:= \inf_{\substack{g(t) \in G(F[[t]]) \\ \val_t(g(t)\cdot T) > 0}} \mu_{\alpha}\bigl(g(t), T\bigr), \\
  \mu_{\alpha}\bigl(g(t), T\bigr) &:= \frac{\alpha_1 \val_t(\det g_1(t)) + \alpha_2 \val_t(\det g_2(t)) + \alpha_3 \val_t(\det g_3(t))}{\val_t(g(t)\cdot T)}.
\end{align*}
By~\cite[Theorems~2.4, 2.5, 4.4 and Corollary~4.2]{Der22}, over any perfect field $F$ and for every $\alpha \in \R_{>0}^3$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
  \item $\rk_{G,F}^{\alpha}(T) = \rk_{G,\overline{F}}^{\alpha}(T)$ (invariance under base-field extension);
  \item $\rk_{G,F}^{\alpha}(T) = \inf_{g \in G(F)} \mathrm{LP}_{\alpha}(\supp(g \cdot T))$, where for a support $S \subseteq [a] \times [b] \times [c]$, $\mathrm{LP}_{\alpha}(S)$ is the minimum of $\alpha_1 \sum_{i=1}^a w_1(i) + \alpha_2 \sum_{j=1}^b w_2(j) + \alpha_3 \sum_{m=1}^c w_3(m)$ over reals $w_\ell(r) \ge 0$ satisfying $w_1(i) + w_2(j) + w_3(m) \ge 1$ for all $(i,j,m) \in S$.
\end{enumerate}
Indeed, for a diagonal $F$-rational $1$-parameter subgroup $\lambda_\ell(t) = \diag(t^{x_\ell(r)})$ with $x_\ell(r) \in \Z_{\ge 0}$, one has $\val_t(\lambda(t)\cdot v) = \min_{(i,j,m)\in S}(x_1(i)+x_2(j)+x_3(m)) =: q > 0$ and $\sum_\ell \alpha_\ell \val_t(\det \lambda_\ell(t)) = \sum_\ell \alpha_\ell \sum_r x_\ell(r)$; dividing by $q$ produces the linear program above.

\begin{lemma}[Explicit $k$-segment weighted rounding]\label{lem:k-segment}
Let $F$ be a perfect field, let $T \in F^{a \times b \times c}$ be a $3$-tensor, and let $k \in \Z_{\ge 1}$. Then
\[
  \SR_F(T) \le \frac{k+1}{k}\,\rk_{G,F}^{(k/2,\,1,\,1)}(T).
\]
By symmetry, the analogous bounds hold for the permuted weight vectors $(1,k/2,1)$ and $(1,1,k/2)$.
\end{lemma}

\begin{proof}
If $T = 0$, both sides vanish. Assume $T \neq 0$ and fix $\varepsilon > 0$. By property~(b), there exist $g \in G(F)$, with $S := \supp(g\cdot T)$, and reals $w_1(i), w_2(j), w_3(m) \ge 0$ such that $w_1(i)+w_2(j)+w_3(m) \ge 1$ for all $(i,j,m) \in S$ and
\[
  \frac{k}{2}\sum_{i=1}^a w_1(i) + \sum_{j=1}^b w_2(j) + \sum_{m=1}^c w_3(m) < \rk_{G,F}^{(k/2,\,1,\,1)}(T) + \varepsilon.
\]
Truncate each weight to $\tilde{w}_\ell(r) := \min(w_\ell(r), 1) \in [0,1]$. For every $(i,j,m) \in S$, either some entry is at least $1$ (so its truncated value is $1$) or none is truncated; thus $\tilde{w}_1(i) + \tilde{w}_2(j) + \tilde{w}_3(m) \ge 1$ still holds on $S$, while $\tilde{w}_\ell(r) \le w_\ell(r)$. For $\ell \in \{1,2,3\}$ and $u \in (0,1]$, define the decreasing nonnegative step function $f_\ell(u) := |\{r : \tilde{w}_\ell(r) \ge u\}|$, so that $\int_0^1 f_\ell(u)\,du = \sum_r \tilde{w}_\ell(r) \le \sum_r w_\ell(r)$.

Define $k$ affine curves $\gamma^{(0)}, \dots, \gamma^{(k-1)} : (0,1) \to (0,1)^3$ by
\[
  \gamma^{(s)}(t) := \frac{1}{k+1}\bigl(2(1-t),\; s+t,\; k-1-s+t\bigr) \qquad (0 \le s \le k-1,\; t \in (0,1)).
\]
For every $s \in \{0,\dots,k-1\}$ and every $t \in (0,1)$, each coordinate of $\gamma^{(s)}(t)$ lies strictly in $(0,1)$ because $2/(k+1) \le 1$ and $k/(k+1) < 1$, and the coordinates sum identically to $1$:
\[
  \gamma^{(s)}_1(t) + \gamma^{(s)}_2(t) + \gamma^{(s)}_3(t) = \frac{2(1-t) + (s+t) + (k-1-s+t)}{k+1} = 1.
\]
Therefore, for every $(i,j,m) \in S$, the condition $\tilde{w}_1(i)+\tilde{w}_2(j)+\tilde{w}_3(m) \ge 1$ forces at least one of $\tilde{w}_1(i) \ge \gamma^{(s)}_1(t)$, $\tilde{w}_2(j) \ge \gamma^{(s)}_2(t)$, or $\tilde{w}_3(m) \ge \gamma^{(s)}_3(t)$. The corresponding coordinate slices of $g \cdot T$ form a valid $F$-slice cover of $g \cdot T$, so
\[
  \SR_F(T) = \SR_F(g \cdot T) \le f_1\bigl(\gamma^{(s)}_1(t)\bigr) + f_2\bigl(\gamma^{(s)}_2(t)\bigr) + f_3\bigl(\gamma^{(s)}_3(t)\bigr).
\]
If we average over $s \in \{0,\dots,k-1\}$ and integrate over $t \in (0,1)$, we obtain
\begin{align*}
  \frac{1}{k}\sum_{s=0}^{k-1} \int_0^1 f_1\bigl(\gamma^{(s)}_1(t)\bigr)\,dt
    &= \frac{k+1}{2} \int_0^{2/(k+1)} f_1(u)\,du \le \frac{k+1}{2}\int_0^1 f_1(u)\,du, \\
  \frac{1}{k}\sum_{s=0}^{k-1} \int_0^1 f_2\bigl(\gamma^{(s)}_2(t)\bigr)\,dt
    &= \frac{k+1}{k} \sum_{s=0}^{k-1} \int_{s/(k+1)}^{(s+1)/(k+1)} f_2(u)\,du \\
    &= \frac{k+1}{k}\int_0^{k/(k+1)} f_2(u)\,du \le \frac{k+1}{k}\int_0^1 f_2(u)\,du,
\end{align*}
and identically $\frac{1}{k}\sum_{s=0}^{k-1} \int_0^1 f_3(\gamma^{(s)}_3(t))\,dt \le \frac{k+1}{k}\int_0^1 f_3(u)\,du$, since $s \mapsto k-1-s$ permutes $\{0,\dots,k-1\}$. From the sum of these three inequalities, it follows that
\[
  \SR_F(T) \le \frac{k+1}{k}\left(\frac{k}{2}\sum_i \tilde{w}_1(i) + \sum_j \tilde{w}_2(j) + \sum_m \tilde{w}_3(m)\right) < \frac{k+1}{k}\Bigl(\rk_{G,F}^{(k/2,\,1,\,1)}(T) + \varepsilon\Bigr).
\]
Letting $\varepsilon \to 0^+$ completes the proof.
\end{proof}

\begin{remark}
Setting $k = 2$ in Lemma~\ref{lem:k-segment} recovers Derksen's bound $\SR_F(T) \le \frac{3}{2}\rk_{G,F}^{(1,1,1)}(T)$~\cite[Proposition~4.9]{Der22} for $3$-tensors via a $2$-segment path.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:E} and Corollary~\ref{cor:E1}]
Part~(1) is Lemma~\ref{lem:k-segment}. For part~(2), if $T = 0$ both sides vanish, so assume $T \neq 0$. Let $L = \mathrm{span}_{\overline{F}}\{A_1,\dots,A_a\} \subseteq \overline{F}^{c \times b}$ be the matrix space spanned by the slices $A_i = M(e_i)$, and put $n_0 := \dim L \le a$. Acting via $\GL_a(\overline{F})$, we may assume that $A_1,\dots,A_{n_0}$ are linearly independent and $A_{n_0+1} = \dots = A_a = 0$. As in~\cite[Proof of Theorem~3.1]{CM22}, $X_r \cong L_r \times \overline{F}^{a - n_0}$ where $L_r := L \cap \cM_r(\overline{F}^{c\times b})$, so $\codim_L(L_r) = \codim_{\overline{F}^a}(X_r) = d$.

If $r = 0$, then $L_0 = \{0\}$ and $d = n_0$. Every nonzero entry $T_{i,j,m}$ satisfies $i \le d$. For $\lambda(t) = (\diag(t,\dots,t,1,\dots,1), I_b, I_c)$ with $d$ copies of $t$, we have $\val_t(\lambda(t)\cdot T) = 1$ and $\rk_{G,\overline{F}}^{\alpha}(T) \le \alpha_1 d$.

Now suppose $r \ge 1$, and let $V$ be an irreducible component of $L_r$ of dimension $\dim L_r$. We must have $V \not\subseteq L_{r-1}$, since otherwise $(r-1)+\codim_L(L_{r-1}) \le (r-1)+d < \GR(T)$, contradicting the minimality of $r$. More generally, for any non-minimal $r$ with $L \subseteq \cM_r$, descending to the smallest $r' \le r$ with $V \not\subseteq L_{r'-1}$ still gives $\rk_{G,\overline{F}}^{\alpha}(T) \le (\alpha_2 + \alpha_3) r' \le (\alpha_2 + \alpha_3) r$. Pick $A \in V \setminus \cM_{r-1}$, so that $\rank(A) = r$, and set $P := L \cap T_A\cM_r \le L$. The tangent-space description in~\cite[Proposition~2.4]{CM22} holds in every characteristic because the ideal of $(r+1)\times(r+1)$ minors is prime over every field~\cite[Theorem~2.10]{BV88}; hence~\cite[Proposition~3.4]{CM22} implies $d' := \codim_L(P) \le \codim_L(L_r) = d$. Choose a basis of $\overline{F}^a$ whose first $d'$ vectors map under $x \mapsto M(x)$ to a basis of a complement $P^\perp$ of $P$ in $L$, whose next $n_0 - d'$ vectors map to a basis of $P$, and whose last $a - n_0$ vectors span $\ker(x \mapsto M(x))$. Choose bases of $\overline{F}^b$ and $\overline{F}^c$ in which $A = \bigl(\begin{smallmatrix} I_r & 0 \\ 0 & 0 \end{smallmatrix}\bigr)$. By~\cite[Proposition~2.4]{CM22}, every matrix in $T_A\cM_r$, and therefore every matrix in $P$, has zero bottom-right $(c-r)\times(b-r)$ block. Thus every nonzero entry $T_{i,j,m} = (A_i)_{m,j}$ in these $\overline{F}$-bases satisfies $i \le d'$, $j \le r$, or $m \le r$. Define
\[
  \lambda_1(t) = \diag(\underbrace{t,\dots,t}_{d'}, 1,\dots,1),\quad
  \lambda_2(t) = \diag(\underbrace{t,\dots,t}_{r}, 1,\dots,1),\quad
  \lambda_3(t) = \diag(\underbrace{t,\dots,t}_{r}, 1,\dots,1).
\]
Then $1 \le \val_t(\lambda(t)\cdot T) < \infty$, and we deduce that
\[
  \rk_{G,\overline{F}}^{\alpha}(T) \le \mu_{\alpha}(\lambda(t), T) \le \alpha_1 d' + (\alpha_2 + \alpha_3) r \le \alpha_1 d + (\alpha_2 + \alpha_3) r.
\]

In both cases ($r = 0$ and $r \ge 1$), base-change invariance~\cite[Theorem~2.5]{Der22} implies $\rk_{G,F}^{\alpha}(T) = \rk_{G,\overline{F}}^{\alpha}(T) \le \alpha_1 d + (\alpha_2 + \alpha_3) r$. Applying Lemma~\ref{lem:k-segment} at $\alpha = (k/2, 1, 1)$ and using the integrality of $\SR_F(T)$, we obtain
\[
  \SR_F(T) \le \left\lfloor \frac{k+1}{k}\left(\frac{k}{2}d + 2r\right)\right\rfloor = \left\lfloor \frac{k+1}{2}\,d + \frac{2(k+1)}{k}\,r \right\rfloor
\]
for every integer $k \ge 1$. When $d = 0$, any integer $k > 2r$ satisfies $\frac{2(k+1)}{k} r < 2r + 1$, and hence $\SR_F(T) \le 2r = 2\GR(T)$ (consistent with the field-invariance of non-commutative rank~\cite{FR04}; cf.\ \cite[Proposition~2.9]{Der22}). For $k = 4$, we have $\frac{k+1}{2} = \frac{2(k+1)}{k} = \frac{5}{2}$; this proves part~(3).

Corollary~\ref{cor:E1}(1) follows from Theorem~\ref{thm:E}(3) together with $\SR_F(A_3)/\GR(A_3) = 3/2$~\cite[\S6]{CM22}. Corollary~\ref{cor:E1}(2) follows from Theorem~\ref{thm:E}(3) and $\GR(T) \le (1-\log_q 2)^{-1}\AR_{\F_q}(T)$~\cite[Proposition~4.1]{CM22}; indeed, $\frac{5}{2(1-\log_3 2)} \approx 6.7738 < 6.78$ and $\frac{5}{2(1-\log_5 2)} \approx 4.3912 < 4.40$.
\end{proof}

\begin{remark}[Sharpness of $5/2$ within weighted $G$-stable rank rounding]
For any positive weights $\alpha = (\alpha_1,\alpha_2,\alpha_3)$ satisfying the reciprocal triangle inequality $1/\alpha_i \le \sum_{j\neq i} 1/\alpha_j$, set $S_\alpha := 1/\alpha_1 + 1/\alpha_2 + 1/\alpha_3$ and $a_i := 2/(\alpha_i S_\alpha) \in (0,1]$. Then $a_1+a_2+a_3 = 2$, so joint mixability of uniform marginals~\cite[Theorem~3.1]{WW16} implies $\SR_F(T) \le \frac{1}{2} S_\alpha\,\rk_{G,F}^{\alpha}(T)$. On a $(d, r, r)$-cover, we normalize $1/\alpha_2 = 1/\alpha_3 = 1$ and set $t := 1/\alpha_1 \in (0,2]$. Minimizing $\frac{1}{2}(t+2)(d/t + 2r) = \frac{d}{2} + 2r + rt + \frac{d}{t}$ then produces $(\sqrt{d/2} + \sqrt{2r})^2$ for $d \le 4r$ (at $t^* = \sqrt{d/r} \in (0,2]$) and $d + 4r$ for $d \ge 4r$ (at $t = 2$, where both expressions equal $8r$ at $d = 4r$). As a function of $x = d/(d+r) \in [0,1]$, the ratio attains its maximum value $\frac{5}{2}$ at $x = 1/5$ (where $d/r = 1/4$, $t^* = 1/2$, and $k = 4$). Thus our elementary $4$-segment curve already achieves the best uniform constant available from a $(d, r, r)$-cover and weighted $G$-stable rank.
\end{remark}

\section{Cyclic-Arc Simplex \texorpdfstring{$3$}{3}-Tensors}\label{sec:simplex}

Fix an integer $n \ge 1$ and put $d := 3n$. Let $F$ be a field, let $K/F$ be a cyclic Galois field extension of degree $d = 3n$, and let $\sigma$ be a generator of $\Gal(K/F) \cong \Z/d$. Define
\[
  \cP_n := \{(a,b) \in \{1,\dots,2n\}^2 : a + b \ge 3n\}, \qquad R_n := |\cP_n| = \binom{n+2}{2}.
\]
Let $X, Y, Z$ be three $F$-vector spaces, each isomorphic to $K^{2n + R_n}$ (so $\dim_F X = \dim_F Y = \dim_F Z = N_n := 3n(2n + R_n)$), with coordinates:
\begin{itemize}[leftmargin=2em]
  \item $x^{(i)} \in K$ ($1 \le i \le 2n$) and $x^{(0,(j,k))} \in K$ ($(j,k) \in \cP_n$) on $X$;
  \item $y^{(j)} \in K$ ($1 \le j \le 2n$) and $y^{(0,(i,k))} \in K$ ($(i,k) \in \cP_n$) on $Y$;
  \item $z^{(k)} \in K$ ($1 \le k \le 2n$) and $z^{(0,(i,j))} \in K$ ($(i,j) \in \cP_n$) on $Z$.
\end{itemize}
Define the $F$-trilinear form $T_n = T_n^{(\mathrm{A})} + T_n^{(\mathrm{B})} + T_n^{(\mathrm{C1})} + T_n^{(\mathrm{C2})} : X \times Y \times Z \to F$ by
\begin{align*}
  T_n^{(\mathrm{A})}  &:= \sum_{(i,j)\in\cP_n} \Tr_{K/F}\!\bigl(x^{(i)}\,\sigma^{-i}(y^{(j)})\,z^{(0,(i,j))}\bigr), \\
  T_n^{(\mathrm{B})}  &:= \sum_{\substack{1 \le i,j,k \le 2n \\ i+j+k = 3n}} \Tr_{K/F}\!\bigl(x^{(i)}\,\sigma^{-i}(y^{(j)})\,\sigma^{-(i+j)}(z^{(k)})\bigr), \\
  T_n^{(\mathrm{C1})} &:= \sum_{(j,k)\in\cP_n} \Tr_{K/F}\!\bigl(x^{(0,(j,k))}\,y^{(j)}\,\sigma^{-j}(z^{(k)})\bigr), \\
  T_n^{(\mathrm{C2})} &:= \sum_{(i,k)\in\cP_n} \Tr_{K/F}\!\bigl(x^{(i)}\,\sigma^{-i}(y^{(0,(i,k))})\,\sigma^{-i}(z^{(k)})\bigr).
\end{align*}
Since $K/F$ is separable, $\Tr_{K/F} \not\equiv 0$, so the $(2n,2n)$ term of $T_n^{(\mathrm{A})}$ ensures $T_n \neq 0$ and $\GR_F(T_n) \ge 1$. When $F = \F_q$, we take $K = \F_{q^{3n}}$ and $\sigma(a) = a^q$.

\begin{lemma}\label{lem:simplex-sr}
For every field $F$ and cyclic degree-$3n$ Galois extension $K/F$:
\begin{enumerate}[label=(\arabic*)]
  \item $1 \le \GR_F(T_n) \le \SR_{\overline{F}}(T_n) \le 3n(2n+1)$.
  \item $\SR_F(T_n) \le 3n(3n+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Fix an $F$-embedding $\tau_0 : K \hookrightarrow \overline{F}$ and put $\tau_m := \tau_0 \circ \sigma^m$ for $m \in \Z/d$. Then $K \otimes_F \overline{F} \xrightarrow{\sim} \overline{F}^{\Z/d}$, $a \otimes 1 \mapsto (\tau_m(a))_m$, satisfies $\tau_m(\sigma^r(a)) = \tau_{m+r}(a)$ and $\Tr_{K/F}(a) = \sum_{m \in \Z/d} \tau_m(a)$. Put $u_m := \tau_m(u)$. Then the base change $T_{n,\overline{F}}$ is a sum over $m \in \{0,\dots,3n-1\}$ (indices modulo~$3n$) of monomials of four types:
\begin{align*}
  \text{(A)}\;& x^{(i)}_m\, y^{(j)}_{m-i}\, z^{(0,(i,j))}_m \; (i+j \ge 3n), &
  \text{(B)}\;& x^{(i)}_m\, y^{(j)}_{m-i}\, z^{(k)}_{m-i-j} \; (i+j+k = 3n), \\
  \text{(C1)}\;& x^{(0,(j,k))}_m\, y^{(j)}_m\, z^{(k)}_{m-j} \; (j+k \ge 3n), &
  \text{(C2)}\;& x^{(i)}_m\, y^{(0,(i,k))}_{m-i}\, z^{(k)}_{m-i} \; (i+k \ge 3n).
\end{align*}
Consider the set of coordinate slices
\[
  \cS := \bigcup_{i=1}^{2n} \{x^{(i)}_0,\dots,x^{(i)}_{i-1}\} \;\cup\; \bigcup_{j=1}^{2n} \{y^{(j)}_0,\dots,y^{(j)}_{j-1}\} \;\cup\; \bigcup_{k=1}^{2n} \{z^{(k)}_0,\dots,z^{(k)}_{k-1}\},
\]
which has cardinality $|\cS| = 3 \sum_{i=1}^{2n} i = 3n(2n+1)$. For every $m \in \{0,\dots,3n-1\}$:
\begin{itemize}[leftmargin=2em]
  \item In (A), either $0 \le m < i$ (so $x^{(i)}_m \in \cS$), or $i \le m \le 3n-1$, whence $0 \le m-i \le 3n-1-i < j$ (so $y^{(j)}_{m-i} \in \cS$).
  \item In (B), either $0 \le m < i$ ($x^{(i)}_m \in \cS$), or $i \le m < i+j$ ($y^{(j)}_{m-i} \in \cS$), or $i+j \le m \le 3n-1$, whence $0 \le m-i-j < 3n-i-j = k$ ($z^{(k)}_{m-i-j} \in \cS$).
  \item In (C1), either $0 \le m < j$ ($y^{(j)}_m \in \cS$) or $j \le m \le 3n-1$, whence $0 \le m-j < k$ ($z^{(k)}_{m-j} \in \cS$).
  \item In (C2), either $0 \le m < i$ ($x^{(i)}_m \in \cS$) or $i \le m \le 3n-1$, whence $0 \le m-i < k$ ($z^{(k)}_{m-i} \in \cS$).
\end{itemize}
Thus $T_{n,\overline{F}}$ is covered by $|\cS| = 3n(2n+1)$ slices over $\overline{F}$. Together with~\cite[Theorem~4.1]{KMZ23}, this shows that $1 \le \GR_F(T_n) \le \SR_{\overline{F}}(T_n) \le 3n(2n+1)$.

(2) Over $F$, every term of (A), (B), and (C2) is $F$-linear in one of $x^{(1)},\dots,x^{(2n)} \in K$, which uses $2n \cdot 3n = 6n^2$ $X$-slices in any $F$-basis of $K$. Every term of (C1) has $(j,k)\in\cP_n$, hence $k \ge 3n-j \ge n$, so it is $F$-linear in one of $z^{(n)},\dots,z^{(2n)} \in K$; this accounts for $(n+1)\cdot 3n = 3n^2+3n$ $Z$-slices. Together these cover $T_n$ with $3n(3n+1)$ slices over $F$.
\end{proof}

\begin{proposition}\label{prop:twoterm}
Let $E$ be a finite field, let $L/E$ be a field extension of degree $d = 3n$ with $|L| = Q = |E|^{3n}$, and let $\tau \in \Gal(L/E)$ be an $E$-automorphism of $L$. Let $T_{n;L,\tau} : (L^{2n+R_n})^3 \to E$ be defined by \textup{(A)}, \textup{(B)}, \textup{(C1)}, \textup{(C2)} with $(K,F,\sigma)$ replaced by $(L,E,\tau)$. Then the zero set $Z(E) := \{(x,y) : T_{n;L,\tau}(x,y,z) = 0\ \forall z\}$ has cardinality
\[
  \#Z(E) = \bigl((3n+2)Q - (3n+1)\bigr)\, Q^{2R_n + n - 2}.
\]
\end{proposition}

\begin{proof}
Since $L/E$ is separable, the trace pairing $(a,b) \mapsto \Tr_{L/E}(ab)$ is nondegenerate on $L$, and $\Tr_{L/E}(a\,\tau^{-r}(z)) = \Tr_{L/E}(\tau^r(a)\,z)$ for every $r \in \Z$. Hence $(x,y) \in Z(E)$ if and only if the following equations hold in the field $L$:
\begin{align}
  &x^{(i)}\,\tau^{-i}(y^{(j)}) = 0 \qquad \forall (i,j) \in \cP_n, \label{eq:A}\\
  &\sum_{\substack{1 \le i,j \le 2n \\ i+j = 3n-k}} \tau^{i+j}(x^{(i)})\,\tau^j(y^{(j)})
   + \sum_{\substack{1 \le j \le 2n \\ j+k \ge 3n}} \tau^j(x^{(0,(j,k))})\,\tau^j(y^{(j)})
   + \sum_{\substack{1 \le i \le 2n \\ i+k \ge 3n}} \tau^i(x^{(i)})\,y^{(0,(i,k))} = 0 \label{eq:k}
\end{align}
for every $k \in \{1,\dots,2n\}$. Put $i^* := \max(\{0\} \cup \{1 \le i \le 2n : x^{(i)} \neq 0\})$ and $j^* := \max(\{0\} \cup \{1 \le j \le 2n : y^{(j)} \neq 0\})$. We partition $\{0,\dots,2n\}^2$ into five disjoint regimes:
\begin{enumerate}[leftmargin=2em]
  \item \emph{$i^* + j^* \ge 3n$.} Then $i^*, j^* \ge n \ge 1$, so $(i^*,j^*)\in\cP_n$, and~\eqref{eq:A} gives $x^{(i^*)}\tau^{-i^*}(y^{(j^*)}) = 0$ in the field $L$. This is impossible, so this regime contributes no solutions.
  \item \emph{$i^* \ge 1$, $j^* \ge 1$, and $n \le i^*+j^* \le 3n-1$.} Put $k_0 := 3n-i^*-j^* \in \{1,\dots,2n\}$ and evaluate~\eqref{eq:k} at $k = k_0$. In the first sum, $i+j = i^*+j^*$ with $i \le i^*$ and $j \le j^*$ leaves only $(i^*,j^*)$. In the second sum, $j \ge i^*+j^* > j^*$ forces $y^{(j)} = 0$. In the third sum, $i \ge i^*+j^* > i^*$ forces $x^{(i)} = 0$. Thus~\eqref{eq:k} reduces to $\tau^{i^*+j^*}(x^{(i^*)})\tau^{j^*}(y^{(j^*)}) = 0$, which is impossible in $L$; hence this regime also contributes no solutions.
  \item \emph{$i^* = 0$ and $n \le j^* \le 2n$.} Here $x^{(1)}=\dots=x^{(2n)}=0$, so~\eqref{eq:A} and the first and third sums of~\eqref{eq:k} vanish identically. There are $(Q-1)Q^{j^*-1}$ choices for $y^{(1..2n)}$ and $Q^{R_n}$ free choices for $y^{(0,\cdot)}$. In the second sum of~\eqref{eq:k}, every term vanishes whenever $k < 3n-j^*$ because $j > j^*$. For each of the $j^*-n+1$ indices $k \in \{3n-j^*,\dots,2n\}$, the auxiliary variable $x^{(0,(j^*,k))}$ appears only in equation~\eqref{eq:k} with nonzero coefficient $\tau^{j^*}(y^{(j^*)})$, so it is uniquely determined by the remaining coordinates. Each $j^*$ therefore contributes $(Q-1)Q^{j^*-1} Q^{R_n} Q^{R_n-(j^*-n+1)} = (Q-1)Q^{2R_n+n-2}$ solutions, and across all $n+1$ choices of $j^*$ we obtain $(n+1)(Q-1)Q^{2R_n+n-2}$ solutions.
  \item \emph{$j^* = 0$ and $n \le i^* \le 2n$.} Symmetrically, each $i^* \in \{n,\dots,2n\}$ uniquely determines $y^{(0,(i^*,k))}$ for $k \in \{3n-i^*,\dots,2n\}$, so the $n+1$ choices of $i^*$ contribute $(n+1)(Q-1)Q^{2R_n+n-2}$ solutions.
  \item \emph{$i^*+j^* \le n-1$.} Every pair in $\cP_n$ has $i+j \ge 3n > i^*+j^*$, and every $k \le 2n$ has $3n-k \ge n > \max(i^*+j^*, i^*, j^*)$, so every term in~\eqref{eq:A} and~\eqref{eq:k} vanishes identically. The case $i^* = 0$ contributes $Q^{2R_n+n-1}$ solutions, and each $i^* \in \{1,\dots,n-1\}$ contributes $(Q-1)Q^{i^*-1} \cdot Q^{n-1-i^*} \cdot Q^{2R_n} = (Q-1)Q^{2R_n+n-2}$ solutions; the total for this regime is $(nQ - (n-1)) Q^{2R_n+n-2}$ solutions.
\end{enumerate}
Summing the counts from the five regimes gives $(2(n+1)(Q-1) + nQ - (n-1)) Q^{2R_n+n-2} = ((3n+2)Q - (3n+1)) Q^{2R_n+n-2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:simplex}]
We first treat the finite-field assertions in parts~(1)--(3). Let $F = \F_q$, $K = \F_{q^{3n}}$, and $\sigma(a) = a^q$. For any $m \ge 1$ with $\gcd(m,3n)=1$, the base change $L := K \otimes_{\F_q} \F_{q^m} \cong \F_{q^{3nm}}$ is a field of degree $3n$ over $E := \F_{q^m}$ with $Q = q^{3nm}$, $\tau = \sigma \otimes \id_E \in \Gal(L/E)$, and $(T_n)_E = T_{n;L,\tau}$. Proposition~\ref{prop:twoterm} establishes the point-count identity in~(2), and subtracting $\log_{q^m}\#Z_{T_n}(\F_{q^m})$ from $2N_n = 3n(4n+2R_n)$ produces
\begin{equation}\label{eq:Tn-AR}
  \AR_{\F_{q^m}}(T_n) = 3n(3n+1) - \frac{\log\bigl(3n+2 - (3n+1)q^{-3nm}\bigr)}{m\log q}.
\end{equation}
For $m = 1$, the inequality $1 \le \GR(T_n) \le \SR_{\overline{\F}_q}(T_n) \le 3n(2n+1)$ from Lemma~\ref{lem:simplex-sr}(1) implies~(3), while $C_3(q) \le 2$ holds by~\cite[Theorem~2.5(2)]{BL25}. As $m \to \infty$ along $\gcd(m,3n)=1$, we obtain $\limsup_m \AR_{\F_{q^m}}(T_n) \ge 3n(3n+1)$, whereas $\liminf_m \AR_{\F_{q^m}}(T_n) = \GR(T_n) \le 3n(2n+1)$ by~\cite[Theorem~5.3]{Gan26}; this proves~(2). Now choose $m$ with $\gcd(m,3n)=1$ and $\frac{\log(3n+2)}{m\log q} < 1$. By Lovett's bound~\cite{Lov19},
\[
  \SR_{\F_q}(T_n) \ge \SR_{\F_{q^m}}(T_n) \ge \AR_{\F_{q^m}}(T_n) > 3n(3n+1) - 1,
\]
so integrality and Lemma~\ref{lem:simplex-sr}(2) force $\SR_{\F_q}(T_n) = 3n(3n+1)$. From Derksen's bound $\frac{2}{3}\SR_{\F_q}(T_n) \le \SR_{\overline{\F}_q}(T_n)$~\cite{Der22}, we deduce $2n(3n+1) \le \SR_{\overline{\F}_q}(T_n) \le 3n(2n+1)$ and $c_3(\F_q) = 3/2$. Finally,~\eqref{eq:Tn-AR} at $m=1$ together with $\AR_{\F_q}(T) \le \SR_{\F_q}(T) \le \frac{3}{2}\SR_{\overline{\F}_q}(T)$ shows that $\sup_{T \neq 0} \AR_{\F_q}(T)/\SR_{\overline{\F}_q}(T) = 3/2$.

We next prove part~(4). Fix $n \ge 1$. By Dirichlet's theorem there exists a prime $\ell \equiv 1 \pmod{3n}$, and the unique degree-$3n$ subfield $K \subset \Q(\zeta_\ell)$ is cyclic Galois over $\Q$. Given any cyclic degree-$3n$ Galois number field $K/\Q$ with generator $\sigma$, define $T_n^{\Z} : (\cO_K^{2n+R_n})^3 \to \Z$ by (A)--(C2) using $\Tr_{K/\Q}$; in any $\Z$-basis of $\cO_K$, $T_n^{\Z}$ is an $N_n \times N_n \times N_n$ integral tensor. By Lemma~\ref{lem:simplex-sr}(1) over $\Q$, we have $1 \le \GR_{\C}(T_n^{\Z}) \le \SR_{\C}(T_n^{\Z}) \le 3n(2n+1)$. For any prime $p \nmid \disc(\cO_K)$, the quotient $\cO_K/p\cO_K$ is \'etale over $\F_p$ and $\Tr_{K/\Q} \bmod p = \Tr_{(\cO_K/p\cO_K)/\F_p}$.
\begin{itemize}[leftmargin=2em]
  \item If $p$ is inert in $K/\Q$ (a set of primes of natural density $\varphi(3n)/(3n)$ by Chebotarev's theorem~\cite{Neu99}), then $L_p := \cO_K/p\cO_K \cong \F_{p^{3n}}$ is a field and $T_n^{\Z} \bmod p = T_{n;L_p,\bar\sigma}$. Proposition~\ref{prop:twoterm} then shows that $\AR_{\F_p}(T_n^{\Z}) = 3n(3n+1) - \frac{\log(3n+2-(3n+1)p^{-3n})}{\log p} \to 3n(3n+1)$.
  \item If $p$ splits completely in $K/\Q$ (natural density $1/(3n)$), fix $\pi_0 : \cO_K \to \cO_K/\fp_0 \cong \F_p$ and set $\pi_m := \pi_0 \circ \sigma^m$. By the Chinese remainder theorem, $\cO_K/p\cO_K \xrightarrow{\sim} \F_p^{\Z/(3n)}$ intertwines $\sigma$ with the coordinate shift, so the cover $\cS$ of Lemma~\ref{lem:simplex-sr}(1) is defined over $\F_p$; hence $\AR_{\F_p}(T_n^{\Z}) \le \SR_{\F_p}(T_n^{\Z}) \le 3n(2n+1)$.
\end{itemize}
Together with $1 \le \liminf_p \AR_{\F_p}(T_n^{\Z}) = \GR_{\C}(T_n^{\Z}) \le 3n(2n+1)$~\cite[Theorem~8.1]{KMZ23}, these two limits establish~(4).

Finally, we prove part~(1) over an arbitrary number field $F$. Pick a prime $\ell \equiv 1 \pmod{3n}$ with $\ell \nmid \disc(\cO_F)$, and let $K_0 \subset \Q(\zeta_\ell)$ be the cyclic degree-$3n$ subfield with generator $\sigma$. Since $K_0/\Q$ is ramified only at $\ell$ whereas $F/\Q$ is unramified at $\ell$, the intersection $K_0 \cap F$ is everywhere unramified over $\Q$, so $K_0 \cap F = \Q$ by Minkowski's theorem~\cite{Neu99}. Hence $K := FK_0 \cong K_0 \otimes_{\Q} F$ is cyclic Galois of degree $3n$ over $F$ with $\Gal(K/F) = \langle \sigma \rangle$. Set $T_n := T_n^{\Z} \otimes_{\Z} F$ (built from $\cO_{K_0}$). By Lemma~\ref{lem:simplex-sr}, $\SR_{\overline{F}}(T_n) \le 3n(2n+1)$ and $\SR_F(T_n) \le 3n(3n+1)$. Write $s := \SR_F(T_n)$, fix an $F$-slice decomposition of $T_n$ of length $s$ in a $\Z$-basis of $\cO_{K_0}^{2n+R_n}$, and choose $\Delta_{\mathrm{den}} \in \cO_F \setminus \{0\}$ clearing all denominators of its coefficients. Set $D_0 := |\disc(\cO_{K_0})|\cdot[\cO_K : \cO_F\cO_{K_0}]$. By Chebotarev's density theorem for $K/F$, there exists a prime ideal $\fp$ of $\cO_F$ that is inert in $K/F$, does not divide $D_0 \Delta_{\mathrm{den}}$, and has norm $q_\fp := |\cO_F/\fp| > 3n+2$. Then $\cO_{K_0} \otimes_{\Z} (\cO_F/\fp) \cong \cO_K/\fp\cO_K =: L_\fp$ is a degree-$3n$ field extension of $E_\fp := \cO_F/\fp \cong \F_{q_\fp}$ with $T_n \bmod \fp = T_{n;L_\fp,\bar\sigma}$, and reducing the $F$-slice decomposition modulo~$\fp$ yields a slice decomposition over $E_\fp$ of length $s$. By~\cite{Lov19} and Proposition~\ref{prop:twoterm},
\begin{align*}
  s \ge \SR_{E_\fp}(T_n \bmod \fp) &\ge \AR_{E_\fp}(T_n \bmod \fp) \\
    &= 3n(3n+1) - \frac{\log\bigl(3n+2-(3n+1)q_\fp^{-3n}\bigr)}{\log q_\fp} > 3n(3n+1) - 1,
\end{align*}
since $q_\fp > 3n+2$. Thus $s = 3n(3n+1)$. As $F$ is perfect, Derksen's bound~\cite{Der22} implies $2n(3n+1) \le \SR_{\overline{F}}(T_n) \le 3n(2n+1)$ and $c_3(F) = 3/2$.
\end{proof}

\section{\'Etale-Algebra Tensors and Finite-Field Oscillation Patterns}\label{sec:Q175}

Let $k$ be any field with separable closure $k^{\mathrm{sep}} \subseteq \bar k$, and let $E$ be a finite \'etale $k$-algebra of dimension $D = \dim_k E \ge 2$. Then $E \otimes_k \bar k \cong \bar k^J$, where $J := \Hom_{k\text{-alg}}(E, k^{\mathrm{sep}}) = \Hom_{k\text{-alg}}(E, \bar k)$ is a finite $\Gal(k^{\mathrm{sep}}/k)$-set of size $D$. For $x \in E$, let $\mu(x) \in \End_k(E)$ denote multiplication by $x$, and let $\tr_k : \End_k(E) \to k$ denote the $k$-linear endomorphism (matrix) trace, distinct from the field trace $\Tr_{K/F}$ of Section~\ref{sec:simplex}. Define the basis-free $k$-subspace
\[
  \cM_0(E) := \bigl\{\Gamma \in \End_k(E) : \tr_k(\mu(x) \circ \Gamma) = 0 \text{ for all } x \in E\bigr\}.
\]

\begin{lemma}\label{lem:M0}
Under $E \otimes_k \bar k \cong \bar k^J$ identifying $\End_k(E) \otimes_k \bar k \cong M_{J \times J}(\bar k)$, $\cM_0(E) \otimes_k \bar k$ is precisely the space of matrices $\Gamma = (\gamma_{i,j})_{i,j \in J}$ with $\gamma_{i,i} = 0$ for all $i \in J$. In particular, $\dim_k \cM_0(E) = D(D-1)$ in every characteristic, including when $\mathrm{char}(k) \mid D$.
\end{lemma}

\begin{proof}
Base-changing $\Phi : \End_k(E) \to \Hom_k(E, k)$, $\Phi(\Gamma)(x) = \tr_k(\mu(x) \circ \Gamma)$, to $\bar k$ preserves kernels and traces. In the idempotent basis $(e_i)_{i \in J}$ of $\bar k^J$, we have $\mu(e_i) = E_{i,i}$ and hence $\tr_{\bar k}(\mu(e_i)\circ \Gamma) = \gamma_{i,i}$. Thus $\ker(\Phi \otimes \bar k) = \{\Gamma : \gamma_{i,i} = 0\ \forall i \in J\}$ has dimension $D^2 - D$.
\end{proof}

Define the $k$-bilinear map ($D^2 \times 2D \times 2D$ tensor over $k$)
\begin{equation}\label{eq:BE-def}
  B_E : \bigl(E \times \cM_0(E)\bigr) \times (E \times E) \longrightarrow E \times E, \qquad
  B_E\bigl((\lambda,\Gamma),\,(u,v)\bigr) := \bigl(\lambda v,\; \lambda u + \Gamma(v)\bigr).
\end{equation}

\begin{proposition}\label{prop:BE}
\begin{enumerate}[label=(\arabic*)]
  \item Over $\bar k$, the zero variety $Z_{B_E,\bar k} \subseteq \A^{D^2+2D}_{\bar k}$ has dimension $D^2+1$, so $\GR_k(B_E) = 2D - 1$. Its top-dimensional irreducible components are the $D$ closures $C_{i_0} := \overline{U_{i_0}}$ ($i_0 \in J$) of
  \begin{align*}
    U_{i_0} := \bigl\{(\lambda,\Gamma,u,v) :\; &\lambda_{i_0}=0,\; v_{i_0}\neq 0, \\
      &\lambda_i\neq 0,\; v_i=0,\; u_i = -\lambda_i^{-1}\gamma_{i,i_0}v_{i_0}\ \forall i \in J\setminus\{i_0\}\bigr\},
  \end{align*}
  each of dimension $D^2+1$, on which $\Gal(k^{\mathrm{sep}}/k)$ acts equivariantly with $J$. Moreover, $L_0 := \{u=v=0\}$ is a $k$-defined irreducible component of dimension $D^2$.
  \item When $k = \F_q$, for every $m \ge 1$ let $e := q^m$ and let $\cO_m$ be the set of orbits of $\varphi^m$ on $J$, where $\varphi$ is the $q$-power Frobenius. Then
  \[
    \#Z_{B_E}(\F_{q^m}) = \sum_{\substack{S,T \subseteq J \text{ disjoint} \\ \varphi^m\text{-invariant}}} \left(\prod_{o \subseteq S}(e^{|o|}-1)\right)\left(\prod_{o \subseteq T}(e^{|o|}-1)\right) e^{D(D-1)+(D-|S|)-\rho(S,T)},
  \]
  where $\rho(S,T) := \#\{i \in J \setminus S : T \setminus \{i\} \neq \emptyset\}$ equals $0$ if $|T|=0$, $D-|S|-1$ if $|T|=1$, and $D-|S|$ if $|T|\ge 2$. Put $f_m := \#\{i \in J : \varphi^m(i)=i\}$. Then:
  \begin{itemize}[leftmargin=1.5em]
    \item if $f_m \ge 1$, then $\#Z_{B_E}(\F_{q^m}) = f_m e^{D^2+1} + O_D(e^{D^2})$, so $\delta_{B_E}(m) = 0$ and $\kappa_{B_E}(m) = f_m$;
    \item if $f_m = 0$, then $\#Z_{B_E}(\F_{q^m}) = c_m e^{D^2} + O_D(e^{D^2-1})$ with $c_m = 2^{|\cO_m|+1} - 1 \ge 3$, so $\delta_{B_E}(m) = 1$ and $\kappa_{B_E}(m) = c_m$.
  \end{itemize}
  All implied constants depend only on $D$, independent of $q$ and $m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Over $\bar k$, the condition $B_E((\lambda,\Gamma),(u,v)) = 0$ reads $\lambda_i v_i = 0$ and $\lambda_i u_i + \sum_{j \neq i} \gamma_{i,j} v_j = 0$ for all $i \in J$. Partition $Z_{B_E}(\bar k)$ into strata $Z_{S,T}$ indexed by disjoint subsets $S, T \subseteq J$, where $S = \{i : \lambda_i \neq 0\}$ and $T = \{j \in J \setminus S : v_j \neq 0\}$. Set $s = |S|$, $r = D - s$, and $t = |T| \le r$. Fix $(\lambda, v) \in (\bar k^\times)^s \times (\bar k^\times)^t$. For $i \in S$, the equation determines $u_i = -\lambda_i^{-1}\sum_{j \in T} \gamma_{i,j} v_j$ uniquely, and the $r$ coordinates $(u_i)_{i \notin S}$ remain free. For $i \in J \setminus S$, the relation $\sum_{j \in T \setminus \{i\}} \gamma_{i,j} v_j = 0$ imposes one independent linear condition on row $i$ of $\Gamma$ if and only if $T \setminus \{i\} \neq \emptyset$, and these rows are pairwise disjoint across $i \notin S$. Thus $Z_{S,T} \cong \Gm^{s+t} \times \A^{D(D-1)+r-\rho(S,T)}$ is smooth and irreducible of dimension $D^2 + t - \rho(S,T)$. This dimension equals $D^2$ if $t = 0$; it equals $D^2 + 2 - r$ if $t = 1$ (attaining $D^2+1$ precisely when $r = 1$, i.e., $S = J\setminus\{i_0\}$ and $T = \{i_0\}$); and it equals $D^2 - (r - t) \le D^2$ if $t \ge 2$ (with equality if and only if $T = J\setminus S$). Since $\lambda_{i_0} = 0$ on $C_{i_0} = \overline{Z_{J\setminus\{i_0\},\{i_0\}}}$ whereas $\lambda_{i_0} \neq 0$ on $Z_{J\setminus\{i_1\},\{i_1\}}$ for $i_1 \neq i_0$, the $D$ closures $C_{i_0}$ are distinct and exhaust the top-dimensional components. Moreover, $L_0 = \overline{Z_{J,\emptyset}}$ contains points with all $\lambda_i \neq 0$, so $L_0 \not\subseteq \bigcup_{i_0 \in J} C_{i_0}$.

(2) Over $E_m := E \otimes_{\F_q} \F_{q^m} \cong \prod_{o \in \cO_m} \F_{e^{|o|}}$, a pair $(\lambda,v) \in E_m^2$ lies in $Z_{S,T}(\overline{\F}_q)$ if and only if $S$ and $T$ are $\varphi^m$-invariant, $\lambda_o \in \F_{e^{|o|}}^\times$ for $o \subseteq S$, and $v_o \in \F_{e^{|o|}}^\times$ for $o \subseteq T$. For each such $(\lambda,v)$, the equation $\lambda u + \Gamma(v) = 0$ is an $\F_{q^m}$-linear system whose rank equals its $\overline{\F}_q$-rank, so it has $e^{D(D-1)+(D-|S|)-\rho(S,T)}$ solutions. Summing over disjoint $\varphi^m$-invariant $(S,T)$ produces the stated formula. There are $3^{|\cO_m|} \le 3^D$ summands, each a monic polynomial in $e$ of degree $D^2 + |T| - \rho(S,T)$ with at most $2^D$ expanded monomials of coefficient $\pm 1$, so all error constants depend only on $D$. If $f_m \ge 1$, the degree-$D^2+1$ terms are the $f_m$ singletons $T = \{i_0\}$ with $\varphi^m(i_0) = i_0$. If $f_m = 0$, every orbit has size at least $2$, so no $\varphi^m$-invariant subset $T$ has $|T| = 1$. The degree-$D^2$ terms are then all $2^{|\cO_m|}$ pairs $(S,\emptyset)$ together with all $2^{|\cO_m|}-1$ pairs $(S, J\setminus S)$ with $S \neq J$; their total count is $c_m = 2^{|\cO_m|+1} - 1$.
\end{proof}

At $E = \F_{q^2}$ ($D = 2$), Proposition~\ref{prop:BE}(2) yields $3e^4 - 2e^2$ for odd $m$ and $2e^5 + 3e^4 - 6e^3 + 2e^2$ for even $m$, which recovers~\cite[Theorem~B]{Gan26}.

\begin{proof}[Proof of Theorem~\ref{thm:Q175}]
Necessity is~\cite[Theorem~5.2]{Gan26}. For sufficiency, let $D(N)$ be the divisor poset of $N$, so $\delta(m) = \bar\delta(\gcd(m,N))$ for an order-reversing function $\bar\delta : D(N) \to \Z_{\ge 0}$ with $\bar\delta(N) = 0$. If $\bar\delta \equiv 0$, take the zero tensor (or a nonzero $1\times 1\times 1$ tensor). Otherwise let $M := \bar\delta(1) \ge 1$, and for $1 \le j \le M$ set $I_j := \{d \in D(N) : \bar\delta(d) \ge j\}$, a proper nonempty lower set of $D(N)$, so that $\bar\delta = \sum_{j=1}^M \mathbf{1}_{I_j}$. For any proper nonempty lower set $I \subsetneq D(N)$, let $d_1,\dots,d_s$ be the minimal elements of the upper set $D(N) \setminus I$. Since $1 \in I$, each $d_a \ge 2$, and $\gcd(m,N) \notin I$ if and only if $d_a \mid m$ for some $a$. Set $E_I := \prod_{a=1}^s \F_{q^{d_a}}$, which has dimension $D_I = \sum_a d_a \ge 2$. Then the map $\varphi^m$ has a fixed point on $J_I$ if and only if $d_a \mid m$ for some $a$, so Proposition~\ref{prop:BE}(2) implies that $\delta_{B_{E_I}}(m) = \mathbf{1}_I(\gcd(m,N))$. Finally, let $T := \bigoplus_{j=1}^M B_{E_{I_j}}$. Because oscillation functions are additive under direct sums~\cite[Corollary~5.8]{Gan26} (as $Z_{T_1\oplus T_2} = Z_{T_1}\times Z_{T_2}$), we conclude that $\delta_T = \delta$.
\end{proof}

\section{Limits Across Primes and Galois Realisability}\label{sec:Q177}

\subsection{Forward Frobenian theorem and convergence dichotomy}\label{sec:Q177-fwd}

\begin{proof}[Proof of Theorem~\ref{thm:Q177}(1) and~(2)]
Let $T \in \Z^{n_1 \times \dots \times n_r}$ ($r \ge 3$), $n := n_1 + \dots + n_{r-1}$, with affine zero scheme $Z \subseteq \A^n_{\Z}$.

\emph{Step~1 (Partition over $\overline{\Q}$ and Galois field $K$).} Apply the recursive partition of~\cite[Lemma~5.1]{Gan26} to $V_0 := Z_{\overline{\Q}}$: at stage $t \ge 0$, decompose $V_t$ into its irreducible components $C_{t,1},\dots,C_{t,s_t}$, set $P_{t,j} := C_{t,j} \setminus \bigcup_{l\neq j} C_{t,l}$, and set $V_{t+1} := \bigcup_{j<l}(C_{t,j}\cap C_{t,l})$. Since $\dim V_{t+1} < \dim V_t$, this terminates in at most $n+1$ steps and produces a finite $\Gal(\overline{\Q}/\Q)$-stable partition
\[
  Z_{\overline{\Q}} = \bigsqcup_{P \in \cP} P, \qquad P = C_P \setminus B_P,
\]
where each $C_P = \overline{P}$ is irreducible of dimension $d_P$, $B_P = C_P \setminus P$ is a proper closed subset of $C_P$ ($B_P = \emptyset$ if $d_P = 0$), and the pieces of maximal dimension $D_0 := \dim Z_{\overline{\Q}}$ are precisely $C^\circ$ for the top-dimensional components $C$ of $Z_{\overline{\Q}}$. Fix finite lists of defining polynomials for every $C_P$ and $B_P$ (as reduced closed sets), and let $K/\Q$ be the finite Galois extension generated by all coefficients of these polynomials and their $\Gal(\overline{\Q}/\Q)$-conjugates, with $G := \Gal(K/\Q)$.

\emph{Step~2 (Spreading out over $\cO_K[1/M]$).} Choose $M_0 \in \Z_{\ge 1}$ divisible by $|\disc(K/\Q)|$ so that all chosen defining polynomials lie in $R_0[x]$, where $R_0 := \cO_K[1/M_0]$; these define subschemes $\cC_P, \cB_P$, and $\cU_P := \cC_P \setminus \cB_P$ inside $\A^n_{R_0}$. Since $R_0$ is a Dedekind domain, any constructible subset of $\Spec R_0$ containing $\Spec K$ contains $\Spec \cO_K[1/M_1]$ for some $M_1 \in \Z_{\ge 1}$ divisible by $M_0$. By Chevalley's theorem and EGA~$\mathrm{IV}_3$~\cite[Prop.~9.5.5 and Thm.~9.7.7(i)]{EGA4} applied to the finitely many pieces $P \in \cP$, there exists $M_1 \ge 1$ such that over $R_1 := \cO_K[1/M_1]$, for every maximal ideal $\fp \subset R_1$ (lying over a prime $p \nmid M_1$, unramified in $K$):
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item $Z_{\overline{\F}_p} = \bigsqcup_{P \in \cP} \cU_{P,\overline{\F}_p}$ is a disjoint partition;
  \item $(\cC_{P,\overline{\F}_p})_{\mathrm{red}}$ is geometrically irreducible of dimension $d_P$, $\dim \cB_{P,\overline{\F}_p} < d_P$ (with $\cB_{P,\overline{\F}_p} = \emptyset$ if $d_P = 0$), and $\GR_{\F_p}(T) = \GR_{\C}(T) = n - D_0$;
  \item for every $\sigma \in G$, $(\sigma \cC_P)_{\overline{\F}_p} = \cC_{\sigma(P),\overline{\F}_p}$ and $(\sigma \cB_P)_{\overline{\F}_p} = \cB_{\sigma(P),\overline{\F}_p}$ as closed subsets;
  \item letting $\Delta := \max(\{1\}\cup\{\deg f\})$ and $s$ be the maximal length of the fixed defining polynomial lists, B\'ezout's inequality~\cite[Theorem~1]{Hei83} bounds the sum of degrees of the irreducible components of $(\cC_{P,\overline{\F}_p})_{\mathrm{red}}$ and $(\cB_{P,\overline{\F}_p})_{\mathrm{red}}$ uniformly by $B_0 := \Delta^s$, independent of $p$.
\end{enumerate}

\emph{Step~3 (Frobenius, Cafure--Matera, and Chebotarev).} Multiply $M_1$ by all primes $p \le P_0(B_0, n, |\cP|)$ to obtain $M \ge 1$ so that every $p \nmid M$ satisfies $p > 2(n+1)B_0^2$ and relative error at most $1/2$ below, and set $R := \cO_K[1/M]$. For $p \nmid M$, fix $\fp \mid p$ in $R$ and embed $R/\fp \hookrightarrow \overline{\F}_p$. Let $\sigma = \Frob_\fp \in G$ satisfy $\sigma(\alpha) \equiv \alpha^p \pmod{\fp}$ for all $\alpha \in R$. Then $\overline{\sigma(f)}(\varphi_p(x_0)) = \bar f(x_0)^p$, whence $\varphi_p(\cU_{P,\overline{\F}_p}) = \cU_{\sigma(P),\overline{\F}_p}$. Thus in $Z(\F_p) = \bigsqcup_{P \in \cP} \cU_{P,\overline{\F}_p}^{\varphi_p}$:
\begin{itemize}[leftmargin=2em]
  \item if $\sigma(P) \neq P$, then $\cU_{P,\overline{\F}_p}^{\varphi_p} = \emptyset$;
  \item if $\sigma(P) = P$, then $(\cC_{P,\overline{\F}_p})_{\mathrm{red}}$ and $(\cB_{P,\overline{\F}_p})_{\mathrm{red}}$ are $\varphi_p$-stable, hence defined over $\F_p$. When $d_P = 0$, $\cU_{P,\overline{\F}_p}^{\varphi_p}$ is a single $\F_p$-point ($1 = p^0$). When $d_P > 0$, the explicit affine Lang--Weil estimate~\cite{LW54} of Cafure and Matera~\cite[Theorem~7.1]{CM06} and the degree bound $\#\cB_{P,\overline{\F}_p}(\F_p) \le B_0 p^{d_P-1}$ imply that $\#\cU_{P,\overline{\F}_p}^{\varphi_p} = p^{d_P} + O_{B_0,n}(p^{d_P - 1/2})$.
\end{itemize}
Since $0 \in Z(\Q)$ is fixed by $G$, the set $\{P \in \cP : g(P) = P\}$ is nonempty for every $g \in G$. Define
\[
  D(g) := \max\{d_P : g(P) = P\}, \qquad \kappa(g) := \#\{P : g(P) = P,\, d_P = D(g)\}, \qquad \delta(g) := D_0 - D(g).
\]
Properties (i)--(iv) follow immediately from $g(P)=P \iff \langle g \rangle \subseteq \Stab_G(P)$ and $(hgh^{-1})(hP) = hP$. Summing over $\sigma$-fixed pieces, we find $\#Z(\F_p) = \kappa(\sigma) p^{D(\sigma)}(1 + O(p^{-1/2}))$, and taking $n - \log_p(\cdot)$ establishes the asymptotic formula. Chebotarev's density theorem~\cite{Neu99} then determines the set of limit points and their positive rational natural densities; this proves~(1).

For~(2), since $\delta(1) = 0$ occurs on a set of primes of positive density, $\lim_p \AR_{\F_p}(T)$ exists if and only if $\delta \equiv 0$, i.e., $\bigcup_{C\text{ top}} \Stab_G(C) = G$. On a single orbit of size at least $2$, Jordan's theorem~\cite{Ser03} produces a derangement, which forces oscillation. To construct a two-orbit example without a $\Q$-rational top component, take $E = \Q(\sqrt[3]{2}) \times \Q(\sqrt{-3})$, which has dimension $D = 5$ and Galois closure $K = \Q(\sqrt[3]{2},\sqrt{-3})$ with group $G = S_3$, and let $\cO = \Z[\sqrt[3]{2}] \times \Z[\frac{1+\sqrt{-3}}{2}]$ be its maximal order. The $5$ top components of the integral tensor $B_{\cO}$ constructed in Section~\ref{sec:Q177-conv} form $S_3/C_2 \sqcup S_3/A_3$, whose stabilizers cover $S_3$ with no global fixed point. Consequently $\AR_{\F_p}(B_{\cO}) \to \GR_{\C}(B_{\cO}) = 9$ as $p \to \infty$, while $\kappa(\Frob_p)$ takes the values $1, 2, 5$~\cite{BB96,Ser03,Son08}. For abelian $G$, two proper subgroups $H_1, H_2 \subsetneq G$ cannot cover $G$: if neither contains the other, choosing $h_1 \in H_1\setminus H_2$ and $h_2 \in H_2\setminus H_1$ yields $h_1 h_2 \notin H_1 \cup H_2$. Three orbits suffice for $G = C_2 \times C_2$, realised by $E = \Q(\sqrt{2}) \times \Q(\sqrt{3}) \times \Q(\sqrt{6})$, which produces a $36 \times 12 \times 12$ tensor with $\GR_{\C} = 11$ and $\kappa(\Frob_p) \in \{2,6\}$.
\end{proof}

\subsection{Galois realisability converse by integral \texorpdfstring{$3$}{3}-tensors}\label{sec:Q177-conv}

\begin{proof}[Proof of Theorem~\ref{thm:Q177}(3)]
Let $\cC(G)$ be the poset of conjugacy classes of cyclic subgroups of $G$ ordered by subconjugacy. Conditions (i)--(iii) say precisely that $\delta$ descends to an order-preserving function $\bar\delta : \cC(G) \to \Z_{\ge 0}$ with $\bar\delta([\{1\}]) = 0$. If $\bar\delta \equiv 0$, take the zero tensor (or $B_{\Z^2}$). Otherwise put $M_0 := \max \bar\delta \ge 1$ and $U_j := \{[C] \in \cC(G) : \bar\delta([C]) \ge j\}$ for $1 \le j \le M_0$, so that $\delta(g) = \sum_{j=1}^{M_0} \mathbf{1}_{U_j}([\langle g \rangle])$. Since direct sums add $\GR_{\C}$, $\delta$, and $O(p^{-1})$ errors and multiply $\kappa$, it suffices to realise $\mathbf{1}_U([\langle g \rangle])$ for a nonempty upper set $U \subseteq \cC(G) \setminus \{[\{1\}]\}$.

Let $[H_1],\dots,[H_s]$ be the maximal elements of the nonempty lower set $\cC(G) \setminus U$. Each $H_a$ is a proper cyclic subgroup ($[G:H_a] \ge 2$, else $G$ is cyclic and $U = \emptyset$), and $[\langle g \rangle] \notin U$ if and only if $g$ fixes a point of $\bigsqcup_{a=1}^s G/H_a$. Put $L_a := K^{H_a}$, $d_a := [G:H_a] \ge 2$, $E := \prod_{a=1}^s L_a$, $D := \sum_a d_a \ge 2$, and $\cO := \prod_{a=1}^s \cO_{L_a}$, which is free over $\Z$ of rank $D$. Define $\Phi_{\Z} : \End_{\Z}(\cO) \to \Hom_{\Z}(\cO, \Z)$ by $\Phi_{\Z}(\Gamma)(x) := \tr_{\Z}(\mu(x) \circ \Gamma)$ and set $\cM_0(\cO) := \ker(\Phi_{\Z})$.

Since $\Hom_{\Z}(\cO, \Z)$ is free of rank $D$ and $\Phi_{\Z} \otimes \Q$ is surjective by Lemma~\ref{lem:M0}, $\im(\Phi_{\Z})$ is free of rank $D$, so $\cM_0(\cO)$ is a direct summand of $\End_{\Z}(\cO)$ of rank $D(D-1)$. Consequently $\cM_0(\cO)/p\cM_0(\cO) \hookrightarrow \End_{\F_p}(\cO/p\cO)$ is injective for every prime $p$, with image contained in $\cM_0(\cO/p\cO)$. Whenever $p \nmid \disc(\cO) = \prod_a \disc(\cO_{L_a})$, the algebra $\cO/p\cO$ is \'etale over $\F_p$; by Lemma~\ref{lem:M0}, both spaces have $\F_p$-dimension $D(D-1)$, and therefore $\cM_0(\cO)/p\cM_0(\cO) \xrightarrow{\sim} \cM_0(\cO/p\cO)$.

Define the integral $D^2 \times 2D \times 2D$ tensor $B_{\cO}$ by~\eqref{eq:BE-def} on $(\cO \times \cM_0(\cO)) \times (\cO \times \cO) \to \cO \times \cO$. By Proposition~\ref{prop:BE}(1), $\GR_{\C}(B_{\cO}) = 2D - 1$. By the discriminant tower law, every prime dividing $\disc(\cO)$ divides $\disc(K/\Q)$. Let $M$ be $|\disc(K/\Q)|$ multiplied by all primes up to a threshold $P_1(D)$ chosen so that the $O_D(p^{-1})$ relative error in Proposition~\ref{prop:BE}(2) is at most $1/2$ for all $p \nmid M$. For every prime $p \nmid M$, we have $B_{\cO} \bmod p \cong B_{\cO/p\cO}$, and choosing $\fp \mid p$ in $\cO_K$ with $\iota : \cO_K/\fp \hookrightarrow \overline{\F}_p$ produces a $\langle \Frob_\fp \rangle$-equivariant bijection $\bigsqcup_{a=1}^s G/H_a \xrightarrow{\sim} \Hom_{\F_p\text{-alg}}(\cO/p\cO, \overline{\F}_p)$ via $\cO_{L_a}/p\cO_{L_a} \hookrightarrow \cO_K/p\cO_K$. By Proposition~\ref{prop:BE}(2) with $q = p$ and $m = 1$,
\[
  \AR_{\F_p}(B_{\cO}) = (2D-1) + \mathbf{1}_U([\langle \Frob_p \rangle]) - \frac{\log \kappa_U(\Frob_p)}{\log p} + O_D(p^{-1}),
\]
where $\kappa_U(g)$ equals the number of $g$-fixed points on $\bigsqcup_a G/H_a$ if $[\langle g \rangle] \notin U$ and equals $2^{o(g)+1}-1$ (with $o(g)$ the number of $\langle g \rangle$-orbits) if $[\langle g \rangle] \in U$. Forming the direct sum over $j = 1,\dots,M_0$ completes the proof.
\end{proof}

\section{Fixed-\texorpdfstring{$q$}{q} Bounds for Rational Top Components}\label{sec:Q173}

In~\cite[Question~17.3]{Gan26}, Ganz asks whether every $3$-tensor $T \in \F_q^{a \times b \times c}$ whose zero variety $Z_T$ has an $\F_q$-rational top-dimensional component satisfies a uniform bound $\AR_{\F_q}(T) \le \GR(T) + o(1)$ for every prime power $q$ (in particular $q = 2$). Taking direct sums $T^{\oplus N}$ preserves geometrically irreducible $\F_q$-rational top components via $C^N$, so a uniform bound $\AR_{\F_q}(T) \le \GR(T) + O(1)$ over all tensors with a rational top component is equivalent to the inequality $\AR_{\F_q}(T) \le \GR(T)$ with no additive error term: a single example with $\AR_{\F_q}(T) > \GR(T)$ would produce an unbounded linear gap $\AR_{\F_q}(T^{\oplus N}) - \GR(T^{\oplus N}) \to +\infty$. In the proposition below we prove that $\AR_{\F_q}(T) \le \GR(T)$ whenever a top component projects dominantly, establish the same bound whenever $\GR(T) \le 2$, and rule out three natural classes of nonlinear rational kernel bundles.

Let $\pi_X : Z_T \to \A^a_{\overline{\F}_q}$ and $\pi_Y : Z_T \to \A^b_{\overline{\F}_q}$ denote the coordinate projections of $Z_T = Z_{xy}$, and write $Z_{xz} \subseteq \A^a \times \A^c$ and $Z_{yz} \subseteq \A^b \times \A^c$ for the zero varieties in the other two orientations. For any irreducible subvariety $W \subseteq \A^b_{\overline{\F}_q}$ with generic dual-slice rank $r_W := \max_{y \in W}\rank N(y)$, denote by $K_Y(W) := \overline{\{(x,y) : y \in W,\, \rank N(y) = r_W,\, x \in \ker N(y)\}} \subseteq Z_T$ its kernel bundle, and write $K(Y)$ analogously for irreducible $Y \subseteq \A^a_{\overline{\F}_q}$.

\begin{proposition}\label{prop:Q173}
Let $T \in \F_q^{a \times b \times c}$ be a $3$-tensor over any finite field $\F_q$ (including $q = 2$).
\begin{enumerate}[label=(\arabic*)]
  \item If $Z_T$ has a top-dimensional irreducible component $C$ whose projection $\pi_X(C) \subseteq \A^a_{\overline{\F}_q}$ or $\pi_Y(C) \subseteq \A^b_{\overline{\F}_q}$ is dominant (or symmetrically in $Z_{xz}$ or $Z_{yz}$), then $\#Z_T(\F_q) \ge q^{a+b-\GR(T)}$, so $\AR_{\F_q}(T) \le \GR(T)$. More generally, for every $\F_q$-rational top component $C \subseteq Z_T$ with $Y_X := \overline{\pi_X(C)}$ and $Y_Y := \overline{\pi_Y(C)}$,
  \[
    \#Z_T(\F_q) \ge \max\!\Bigl(\#Y_X(\F_q)\,q^{b-r_X},\; \#Y_Y(\F_q)\,q^{a-r_Y}\Bigr),
  \]
  where $r_X = \GR(T) - \codim(Y_X)$ and $r_Y = \GR(T) - \codim(Y_Y)$. By mode-invariance of the existence of an $\F_q$-rational top component~\cite[Corollary~5.7]{Gan26}, any counterexample to $\AR_{\F_q}(T) \le \GR(T)$ with a rational top component must have every rational top component $C \subseteq Z_{xy}$ and every rational top component $C' \subseteq Z_{xz}$, with $Y_Z := \overline{\pi_Z(C')}$, satisfy $\#Y_X(\F_q) < q^{\dim Y_X}$, $\#Y_Y(\F_q) < q^{\dim Y_Y}$, and $\#Y_Z(\F_q) < q^{\dim Y_Z}$, with all three projections proper nonlinear subvarieties.
  \item If $\GR(T) \le 2$, then every top-dimensional irreducible component of $Z_T$ (rational or not) either has a dominant projection onto $\A^a_{\overline{\F}_q}$ or $\A^b_{\overline{\F}_q}$, or is a product of two linear subspaces. Moreover, $Z_T$ has an $\F_q$-rational top component of one of these two kinds, and hence $\AR_{\F_q}(T) \le \GR(T)$ holds over every finite field $\F_q$.
  \item Let $M : \A^a \to \mathrm{Mat}_{c_0 \times b_0}$ be an $\F_q$-linear map.
  \begin{enumerate}[label=(\alph*)]
    \item Suppose $b_0 = c_0 = 2m$ with $m \ge 1$ and $M(x)$ is alternating ($y^T M(x) y \equiv 0$, i.e.\ skew-symmetric with zero diagonal in characteristic~$2$). Then for $B(x,y) = M(x)y$,
    \[
      \#Z_T(\F_q) \ge q^a + (q^{2m}-1)\,q^{a-(2m-1)} = q^{a+1} + q^a - q^{a+1-2m} > q^{a+1}.
    \]
    Hence whenever the Pfaffian hypersurface $\{\Pf(M(x)) = 0\}$ yields a top component of dimension $a+1$ ($\GR(T) = 2m-1$), the strict inequality $\AR_{\F_q}(T) < \GR(T)$ holds, and $Z_T$ carries the dominant top component $K_Y(\A^{2m})$ of dimension $a+1$.
    \item Suppose $b_0 = n \ge 2$, $c_0 = n+s$ with $s \ge 0$, and $B(x,y) = (I_k \otimes M(x))y$ for $y \in (\A^n)^k$ and $k \ge 2$. Then
    \[
      \#Z_T(\F_q) \ge q^a + \frac{q^n-1}{q-1}(q^k-1)\,q^{a-n-s} > q^{a+k-s-1}.
    \]
    Hence whenever $\{x : \rank M(x) \le n-1\}$ has codimension $s+1$ and yields a top component of dimension $a+k-s-1$, the strict inequality $\AR_{\F_q}(T) < \GR(T)$ holds.
    \item Let $d \ge 2$ and $r \ge 1$, and let $Q$ be an elliptic quadratic form in $a = 2d$ variables over $\F_q$ that is smooth away from~$0$, so its associated bilinear form $B_Q$ is non-degenerate (including in characteristic~$2$) and $\#\{x \in \F_q^{2d} : Q(x)=0\} = q^{2d-1}-(q-1)q^{d-1}$. Let $M : \A^{2d} \to \mathrm{Mat}_{2r\times 2r}$ satisfy $\det M(x) = c\,Q(x)^r$ for some $c \in \F_q^\times$, with $\corank M(x) = r$ on a nonempty Zariski-open subset $\{Q=0\}^\circ \subseteq \{Q=0\}$. Then
    \[
      \#Z_T(\F_q) \ge q^{2d-1+r} + (q-1)q^{2d-1} + q^{2r} - (q-1)q^{d-1+r} - q^r + (q-1)q^{d-1} > q^{2d-1+r},
    \]
    so whenever the kernel bundle $C_Q := K(\{Q=0\})$ of dimension $2d-1+r$ is a top component of $Z_T$, the strict inequality $\AR_{\F_q}(T) < \GR(T)$ holds.
  \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(1) If $\overline{\pi_Y(C)} = \A^b_{\overline{\F}_q}$, the generic fiber $\pi_Y^{-1}(y) \cap C$ has dimension $\dim C - b = a - \GR(T)$. Since $\pi_Y^{-1}(y) = \ker N(y)$ has dimension $a - \rank N(y)$, we have $\rank N(y) \le \GR(T)$ generically, and hence everywhere on $\A^b_{\overline{\F}_q}$ by Zariski closedness of $\{y : \rank N(y) \le \GR(T)\}$. Summing over $y \in \F_q^b$, we obtain $\#Z_T(\F_q) = \sum_y q^{a-\rank N(y)} \ge q^b \cdot q^{a-\GR(T)} = q^{a+b-\GR(T)}$. The general inequality for $Y_X = \overline{\pi_X(C)}$ follows identically: generic $x \in Y_X$ satisfies $\rank M(x) \le b - (\dim C - \dim Y_X) = r_X$, so every $x \in Y_X(\F_q)$ satisfies $\rank M(x) \le r_X$; therefore $\#Z_T(\F_q) \ge \#Y_X(\F_q) q^{b-r_X}$, and the bounds for $Y_Y$ and (via~\cite[Corollary~5.7]{Gan26}) $Y_Z$ are symmetric.

(2) If $\GR(T) = 0$, then $T = 0$. Assume $1 \le \GR(T) \le 2$, and let $C$ be any top-dimensional irreducible component of $Z_T$ over $\overline{\F}_q$, with $Y_X = \overline{\pi_X(C)}$, $Y_Y = \overline{\pi_Y(C)}$, $d_X = \codim Y_X$, $r_X = \GR(T) - d_X$, and similarly $d_Y + r_Y = \GR(T)$. If $d_X = 0$ or $d_Y = 0$, then $C$ has a dominant projection. If $r_X = 0$, then $Y_X \subseteq \ker M$, and since $\codim(\ker M) \ge \GR(T) = d_X$, $Y_X = \ker M$ is linear and $C = \ker M \times \A^b$ (symmetrically if $r_Y = 0$). The only remaining case is $\GR(T) = 2$ with $d_X = r_X = d_Y = r_Y = 1$. By part~(1), $\rank M(x) \le 1$ on $Y_X$. Moreover, $\rank M(x)$ cannot vanish identically on $Y_X$, else $Y_X \times \A^b \subseteq Z_T$ would have dimension $a + b - 1 > \dim Z_T = a + b - 2$. Hence the Zariski-open subset $Y_X^\circ := \{x \in Y_X : \rank M(x) = 1\}$ is nonempty. The kernel bundle $K(Y_X) = \overline{\{(x,y) : x \in Y_X^\circ,\, y \in \ker M(x)\}}$ is irreducible of dimension $(a-1)+(b-1) = \dim C$ and contains $C \cap \pi_X^{-1}(Y_X^\circ)$, so $C = K(Y_X)$. Thus for every $x \in Y_X^\circ$, the linear hyperplane $\ker M(x)$ of dimension $b-1$ lies in the irreducible $(b-1)$-dimensional hypersurface $Y_Y$, which forces $Y_Y = \ker M(x)$. Hence $Y_Y$ is a single linear hyperplane in $\A^b$. Moreover $M(x)|_{Y_Y} = 0$ for all $x \in Y_X$, so $Y_X \subseteq \{x : M(x)|_{Y_Y} = 0\}$; since $\GR(T) = 2 > 1$, this linear subspace has codimension at least $1$, hence equals $Y_X$, and $C = Y_X \times Y_Y$ is a product of two linear hyperplanes.

This establishes the geometric dichotomy for every top component of $Z_T$. If some top component $C$ has a dominant projection (say onto $\A^b$), then $C = K_Y(\A^b)$ is automatically $\F_q$-rational and part~(1) implies $\AR_{\F_q}(T) \le \GR(T)$. Otherwise every top component of $Z_T$ is a linear product $U \times W \subseteq Z_T$ with $\dim U + \dim W = a + b - \GR(T)$. For any two such components $U_1 \times W_1$ and $U_2 \times W_2$, both $(U_1 \cap U_2) \times (W_1 + W_2)$ and $(U_1 + U_2) \times (W_1 \cap W_2)$ lie in $Z_T$, so each has dimension at most $a + b - \GR(T)$, while their dimensions sum to $2(a + b - \GR(T))$. Equality therefore holds in both, and $(U_1 \cap U_2) \times (W_1 + W_2)$ is also a top component. Taking $U^* := \bigcap U$ and $W^* := \sum W$ over all finitely many top components produces a unique top component $U^* \times W^*$ with minimal $U^*$ and maximal $W^*$. This component is $\Gal(\overline{\F}_q/\F_q)$-invariant and hence defined over $\F_q$ (cf.~\cite[Theorem~12.1]{Gan26}). By part~(1), $\#Z_T(\F_q) \ge \#U^*(\F_q)\,\#W^*(\F_q) = q^{a+b-\GR(T)}$, so $\AR_{\F_q}(T) \le \GR(T)$.

(3)(a) Since $y^T M(x) y \equiv 0$, every $y \in \F_q^{2m}\setminus\{0\}$ satisfies the nontrivial linear relation $y^T N(y) = 0$, so $\rank N(y) \le 2m - 1$ and $\#\ker N(y)(\F_q) = q^{a-\rank N(y)} \ge q^{a-(2m-1)}$ (which holds even if $a < 2m-1$, since $\#\ker \ge 1$). Summing over $y \in \F_q^{2m}$, we obtain $\#Z_T(\F_q) \ge q^a + (q^{2m}-1)q^{a-(2m-1)} = q^{a+1} + q^a - q^{a+1-2m} > q^{a+1}$.

(3)(b) Restricting the sum $\#Z_T(\F_q) = \sum_{y \in (\F_q^n)^k} \#\{x : M(x)y_1 = \dots = M(x)y_k = 0\}$ to $y=0$ and the $\frac{q^n-1}{q-1}(q^k-1)$ rank-$1$ tuples $y = (\lambda_1 v,\dots,\lambda_k v)$ (each imposing only the $n+s$ equations $M(x)v = 0$, with at least $\max(1, q^{a-n-s}) \ge q^{a-n-s}$ solutions $x$), we obtain
\[
  \#Z_T(\F_q) \ge q^{a+k-s-1}\left(q^{s+1-k} + \frac{q - q^{1-k}}{q-1}\bigl(1 - q^{-n}\bigr)\right) > q^{a+k-s-1},
\]
because for all $q,n,k \ge 2$, $\frac{q-q^{1-k}}{q-1}(1-q^{-n}) \ge (1+q^{-1})(1-q^{-2}) = 1 + q^{-1} - q^{-2} - q^{-3} > 1$.

(3)(c) Put $N_1 := \#\{x \in \F_q^{2d}\setminus\{0\} : Q(x)=0\} = q^{2d-1} - (q-1)q^{d-1} - 1$. Since $\{Q=0\}$ is irreducible over $\overline{\F}_q$ for $d \ge 2$, Zariski upper semicontinuity of corank implies that $\corank M(x) \ge r$ for every $x \in \{Q=0\}\setminus\{0\}$, while $\corank M(0) = 2r$ and $\corank M(x) = 0$ when $Q(x) \neq 0$. Hence
\[
  \#Z_T(\F_q) \ge (q^{2d} - 1 - N_1) + N_1 q^r + q^{2r} = q^{2d-1+r} + E,
\]
where with $u := q^d \ge 4$, $v := q^r \ge 2$, and $\alpha := (q-1)/q \in [1/2, 1)$,
\[
  E = \alpha u^2 + v^2 - \alpha u v - v + \alpha u = \alpha\left(u - \frac{v}{2}\right)^2 + \left(1 - \frac{\alpha}{4}\right)v^2 - v + \alpha u.
\]
Since $1 - \alpha/4 > 3/4$ and $v \ge 2$, we have $(1 - \alpha/4)v^2 - v > \frac{1}{2}v > 0$, so $E > 0$ for all $q \ge 2$, $d \ge 2$, and $r \ge 1$.
\end{proof}

\begin{remark}[Computational cross-checks]
Although none of the proofs in this paper rely on computer calculations, we independently checked small instances of the constructions and identities in Sections~\ref{sec:weighted}--\ref{sec:Q173} using a Python script included with the ancillary files, working in exact integer and rational arithmetic. These checks confirm the $k$-segment identities of Lemma~\ref{lem:k-segment} for $1 \le k \le 12$, the coordinate covers of Lemma~\ref{lem:simplex-sr} for $1 \le n \le 4$, the point counts of Propositions~\ref{prop:twoterm} and~\ref{prop:BE}(2) in small cases (including $\#Z_{T_1}(\F_2) = 1{,}179{,}648$ and characteristic $3 \mid D = 3$), and good reduction modulo $p$ for the integral models of Theorems~\ref{thm:simplex}(4) and~\ref{thm:Q177}(2).
\end{remark}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}